\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Local laws for large prime factors of polynomial values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cA}{\mathcal A}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cR}{\mathcal R}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\tran}{\mathsf T}
\newcommand{\ep}{\varepsilon}
\newcommand{\conf}{\mathfrak a}
\newcommand{\vect}{\boldsymbol{1}}
\newcommand{\ii}{\mathrm i}
\newcommand{\wo}{\mathbin{\|}}
\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Local laws for large prime factors\\[3pt]
of polynomial values\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $n$ be uniform in $(X,2X]$ and let $Z_j$ count the prime
factors of $n^2+1$ exceeding $X^{\exp(-j)}$, with multiplicity.
The sum over $1\le j\le\log\log X$ of the relative entropies
of $\Law(Z_j)$ with respect to the Poisson laws of the same
means is bounded uniformly in $X$. We prove a joint version
for squarefree polynomials, with either convention for
multiplicity. The proof couples the factorizations at all
thresholds and uses a quadratic estimate for the Charlier
coefficients of an arbitrary random variable.

For $Z'_j$ formed with $(n+1)^2+1$, the number of $j\le T$
with $(Z_j,Z'_j)=(j,j)$, multiplied by $2\pi/\log T$, converges
to the exponential law of mean one as $T\to\infty$ with
$T\le\log\log X$. Moving the target by $\lfloor x\sqrt j\rfloor$
coordinatewise for $x\in\R^2$ gives a gamma law of shape
$\exp(-|x|^2/2)$. We give the joint law at intermediate
separations and determine the optimal summation weights for
local limits with an additional bounded weight on $n$.

A bias of the Liouville function on $n^2+1$ forces an excess
in a single positive count at even or at odd thresholds.
Away from the parity frequency we prove a square summable
bound for the corresponding correlations. The required
upper bound at parity remains open.
\end{abstract}
\tableofcontents
\clearpage
\section{The distribution as the prime cutoff varies}\label{sec:results}

How often do two polynomial values have the same number
of large prime factors? Consider $n^2+1$ and $(n+1)^2+1$.
Fix a large $X$, take $n$ uniformly among the integers in
$(X,2X]$ and write
\[
  z_t=X^{\exp(-t)},\qquad
  Z_{t,1}=\Omega_{>z_t}(n^2+1),\qquad
  Z_{t,2}=\Omega_{>z_t}((n+1)^2+1).
\]
Here $\Omega_{>z}(m)$ counts prime factors of $m$ exceeding $z$,
with multiplicity. For the convention without multiplicity
we write $\omega_{>z}(m)$. Among the conclusions of this paper are
\begin{align}
 \sum_{1\le j\le\log\log X}\frac1{\sqrt j}
   \left|\sqrt j\,\Pp(Z_{j,1}=Z_{j,2})-\frac1{2\sqrt\pi}\right|^2
       &\ll1,\label{eq:intro1}\\
 \sum_{1\le j\le\log\log X}\frac1j
   \left|j\,\Pp(Z_{j,1}=Z_{j,2}=j)-\frac1{2\pi}\right|^2
       &\ll1.\label{eq:intro2}
\end{align}
In particular the sum of the weights at which the absolute
error inside either pair of bars exceeds $\ep$ is $O(\ep^{-2})$.
The integer $j$ varies at a fixed summation length $X$.

To see the distinction between the two estimates, fix $n$
and count the visits to the prescribed levels as $j$ runs
from $1$ to $T$. The expected number grows on the scale
$\sqrt T$ in \eqref{eq:intro1} and $\log T$ in
\eqref{eq:intro2}. In both cases the fluctuations are of the
same order as the expectation. They determine the cost of
retaining an arbitrary bounded weight on $n$ in a local limit
theorem.

There is also a question about the factors below the cutoff.
For $Z_{j,1}=j$, does it occur with the expected frequency
that the remaining factors are even in number? We show that
an upper bound for this one count, with $j$ held fixed
before $X$ tends to infinity, would give Chowla's conjecture
for the Liouville function on $n^2+1$. The last cutoff, at
which the entire factorization is counted, could itself be
exceptional in every local limit theorem here.

\subsect{Arithmetic setting}
Let $P_1,\ldots,P_r\in\Z[T]$ be fixed nonconstant polynomials
with no repeated factor over $\Q$. Fix $C\ge1$ and
$0<\sigma\le1$. For each $X$ choose integers $h_i$ with
$|h_i|\le X^C$ and set $Q_i(T)=P_i(T+h_i)$. Assume that
the $Q_i$ are pairwise coprime over $\Q$. Choose $n$
uniformly among the integers of an interval in $[-X^C,X^C]$
containing at least $X^\sigma$ integers, deleting the zeros
of the $Q_i$. Take $B\ge1$ fixed and large enough that
$|Q_i(n)|\le X^B$. Write
\[
  b_i=\#\{\text{irreducible factors of }P_i\text{ over }\Q\},
  \qquad L=\log X,\qquad \ell=\log L.
\]
We allow a fixed number of independent choices of $n$
with their respective polynomials and intervals. We use $r$
for the total number of coordinates in that case, and impose
coprimality within each family sharing the same integer.
Let $R$ be the product of the pairwise resultants within
these families, with an empty product equal to one. In
particular $1\le |R|\le X^{O(1)}$.

Choose $1\le M\le\ell-\log\log(3/2)$ and consider $1\le t\le M$.
The vector $Z_t$ has coordinates
\begin{equation}\label{eq:counts}
  Z_{t,i}=\sum_{z_t<p\le X^B}f_i(a_{ip}),\qquad
  a_{ip}=v_p(Q_i(n)),\qquad
     f_i(k)=k\quad\text{or}\quad f_i(k)=\ind_{k>0}.
\end{equation}
The choice of $f_i$ is fixed in $t$, and may depend on $i$.
The default choice of $M$ is its upper bound, so $z_M=3/2$.

One may prescribe the complete list $\conf=(a_{ip}:p\le z_M)$,
including the zero entries. Suppose in each family that the
prescription has positive probability for a uniform residue at
each prime, with valuations tested modulo $p^{1+\max_i a_{ip}}$,
and that
\begin{equation}\label{eq:budget}
        d(\conf):=\prod_{p\le z_M}p^{\max_i a_{ip}}\le X^\kappa,
                     \qquad \kappa=\sigma/100.
\end{equation}
We will prove that every such prescription occurs for $M$
and $X$ sufficiently large. All laws and expectations may be
conditioned on one such prescription, common to all $t$.
For unconditioned results one can always use the default $M$
and stop at any earlier threshold.

Constants may depend on the fixed data, including any fixed
projection of the counts, and are uniform in the shifts,
intervals, prescriptions and $M$. We take $M$ sufficiently
large when conditioning. In sums over $j$, the indices are
integers in $[1,M]$ unless otherwise specified. The estimates
for sums of errors also hold on the intersection of this
interval with any single translate of $\Z$, with the same
constants. Visits and the uses of even and odd indices
refer to the integer grid. Estimates for a single real
threshold use the letter $t$.

\subsect{Relative entropy}
Write $p_t=\Law(Z_t)$ and $\mu_t=\E Z_t$. For
$\tau=(\tau_i)_{1\le i\le r}\in[0,\infty)^r$ let $q_\tau$
denote the product of the Poisson laws of means $\tau_i$,
with a point mass at zero for any zero parameter. We use the
conventions
\[
  \KL(p\wo q)=\sum_{x:\,p(x)>0} p(x)\log\frac{p(x)}{q(x)},
   \qquad
  \tv(p,q)=\frac12\sum_x|p(x)-q(x)|.
\]
Set
\begin{equation}\label{eq:J}
  \cJ=\{1\le j\le M:z_j\ge L^2\}.
\end{equation}
When $|R|$ stays bounded, take $\cJ$ to be the entire set of
indices. This includes any fixed family of pairwise coprime
polynomials.

\begin{thm}\label{th:entropy}
With the above conventions,
\begin{equation}\label{eq:entropy}
               \sum_{j\in\cJ}\KL(p_j\wo q_{\mu_j})\ll1.
\end{equation}
In particular the sum of the squares of the total variation
distances is bounded. For each $\ep>0$ the number of indices
in $\cJ$ where the distance exceeds $\ep$ is $O(\ep^{-2})$.
\end{thm}

The choice of means matters. For example, take $P(n)=n$
and choose $X^2<n\le2X^2$. The mean of $\omega_{>z_j}(n)$
is $j+\log 2+o(1)$ uniformly for $z_j\ge L^2$, by summing
the probabilities of prime divisibility and using Mertens'
theorem. Using $\Pois(j)$ would cost an additional
$((\log 2)^2+o(1))/(2j)$ for large $j$, by
\eqref{eq:projectionkl} below.

\subsect{Local laws}
Let $A:\Z^r\to\Z^d$ be a fixed surjective linear map, with
columns $\alpha_i$. Put
\begin{equation}\label{eq:matrix}
  Y_t=A Z_t,\quad m=\sum_i b_i\alpha_i,\quad
  V=\sum_i b_i\alpha_i\alpha_i^{\tran},\quad
  s=d/2,\qquad c_V=(2\pi)^{-s}(\det V)^{-1/2}.
\end{equation}
Thus $V$ is positive definite. The normalized Gaussian
weight and the sum of the atom scales are
\[
  G_t(k)=c_V\exp\left(-\frac{(k-tm)^{\tran}V^{-1}(k-tm)}{2t}\right),
     \qquad J_T^{(d)}=\sum_{1\le j\le T} j^{-s}.
\]
We abbreviate $J_T^{(d)}$ to $J_T$ when the dimension is clear.

\begin{thm}\label{th:local}
For $d=1,2$ one has
\begin{equation}\label{eq:unweighted}
   \sum_{j\le M} j^{-s}\sup_{k\in\Z^d}
          |j^s\Pp(Y_j=k)-G_j(k)|^2\ll1.
\end{equation}
For any complex $F$ of modulus at most one on the sample space,
\begin{equation}\label{eq:weighted}
   \sum_{j\le M}\frac{j^{-s}}{J_j}\sup_{k\in\Z^d}
      |j^s\E F\ind_{Y_j=k}-G_j(k)\E F|^2\ll1.
\end{equation}
Here $F$ can depend on $X$ and on all the factorizations
but must be the same at every threshold. Neither weight
$j^{-s}/J_j$ in \eqref{eq:weighted} can be multiplied by a
positive function of $j$ tending to infinity. This already
holds for $k=jm$.
\end{thm}

Both estimates use the entire range of indices even for
moving shifts. The weights in \eqref{eq:weighted} are
asymptotic to $1/(2j)$ and $1/(j\log j)$ in dimensions one
and two, respectively. In higher dimensions we will use a
version of \eqref{eq:unweighted} summed over levels with the
exact Poisson law in place of its Gaussian approximation,
see \eqref{eq:unwl2}.

\subsect{Visits to prescribed levels}
For integer indices let $\cL_T=\sum_{j\le T}\ind_{Y_j=jm}$.
Here and below $T\to\infty$ with $T\le M$ and $X\to\infty$.

\begin{thm}\label{th:visits}
In dimension one,
\[
   \frac{\cL_T}{\sqrt T}\ \Longrightarrow\ \frac{|G|}{\sqrt V},
       \qquad G\sim N(0,1).
\]
In dimension two,
\[
   \frac{\cL_T}{c_V\log T}\ \Longrightarrow\ \mathrm{Exp}(1).
\]
Both conclusions hold with convergence of all moments
and allow an arbitrary bounded integer perturbation of $jm$.
In dimension two, replacing the target by
$jm+\lfloor\sqrt j\,x\rfloor$ for $x\in\R^2$ gives the
gamma distribution of shape $\exp(-x^\tran V^{-1}x/2)$ and
scale one. Distinct $x$ give independent limits.
\end{thm}

The exponential law for planar returns is classical
\cite{DarlingKac,ErdosTaylor}. For pairwise collision
times of several independent planar walks, Lygkonis and
Zygouras obtain a gamma law for the total \cite{LZ}
and joint convergence to independent exponentials for
the pairs \cite{LZ2}. Here the targets move deterministically
and we observe a single projected process.

Our argument transfers occupation
counts to a sum of independent, generally nonidentical,
Poisson increments. We give a joint limit for targets with a
common $x$ and separations at several powers of $j$ in
Theorem~\ref{th:curves}. Two targets separated by order
$j^\beta$, $0<\beta<1/2$, in that theorem have limiting
correlation $1-2\beta$.

\subsect{A positive count for polynomial Chowla}
For $P(n)=n^2+1$ on $(X,2X]$, define
\[
   P_j^+(X)=\Pp\big(\Omega_{>z_j}(P(n))=j,\
                 \Omega_{\le z_j}(P(n))\text{ is even}\big).
\]
Here and throughout the paper $\lambda(n)=(-1)^{\Omega(n)}$.

\begin{cor}\label{cor:one}
If
\begin{equation}\label{eq:open}
  \limsup_{j\to\infty}\ \limsup_{X\to\infty}
       \sqrt{j}\, P_j^+(X)\le \frac{1}{2\sqrt{2\pi}},
\end{equation}
then $\sum_{n\le X}\lambda(n^2+1)=o(X)$. It suffices to
impose \eqref{eq:open} on a set of indices on which the
even and odd subseries of $\sum 1/j$ both diverge.
\end{cor}

This is a sufficient condition. We also obtain an averaged
equivalence in \S\ref{sec:signs}. At frequencies separated
from parity, the squares of the correlations of the small
sign with the phase of the large count have bounded sum
without weights, see \eqref{eq:band}. The constant in
\eqref{eq:open} is half of the one for the full central
level. The exact cost of distinguishing the two signs is
the unknown mean of $\lambda(P(n))$.

\subsect{Relation to earlier work}
The probabilistic model of prime divisors goes back to
Kubilius \cite{Kubilius}. Quantitative comparisons are
closely connected to the sieve, as in Barban and Vinogradov
\cite{BV}, Tenenbaum \cite{Tenenbaum}, Chen, Jaramillo and
Yang \cite{CJY}, and Gorodetsky \cite{Gorodetsky}.
In particular, \cite[Corollary~2.5]{Gorodetsky} gives total
variation bounds for the vector of divisibility indicators
up to a cutoff, outside a fixed initial range of primes, for
a polynomial evaluated at a random integer or a random prime.
For local estimates for the number of distinct small
prime factors of a uniform integer, see Alladi and Molnar
\cite{AM} and Tenenbaum \cite{TenenbaumSmall}. Weber
\cite[Theorem~1.6]{Weber} compares small fluctuations of
the count as the cutoff varies with those of Brownian
motion. We study counts above the cutoff, including visits
to individual lattice points.
Ford obtained joint Poisson approximations for prime
factors in sets \cite{Ford} and studied shifted primes
\cite{FordShift}. Gounder and Schmidt \cite{GS} study how the
quality of the model depends on the set of primes selected.
A related question, central to the work of Arratia
\cite{Arratia}, asks for a coupling that keeps the two
factorizations close. See also Haddad and Koukoulopoulos
\cite{HK} for size-sensitive couplings. Our argument uses
the number of changes in a multiset of prime factors and
keeps track of the cost of a change at an individual
level of the count.

For upper bounds on individual joint probabilities, Goudout
\cite[Th\'eor\`eme~3]{Goudout} treats $\omega(n)$ and
$\omega(n+b)$, and Tenenbaum \cite[Th\'eor\`eme~1]{TenenbaumJoint}
treats the distinct prime counts of several irreducible
polynomial values. Goudout \cite[Th\'eor\`eme~1]{Goudout2}
also bounds simultaneous concentration for additive
functions on such values.

For the full counts on consecutive integers,
Charamaras and Richter \cite[Theorem~A]{CR} prove asymptotic
independence of $\Omega(n)$ and $\Omega(n+1)$ for products
of bounded test functions under logarithmic averaging.
Wang and Yi \cite[Theorem~1.7]{WY} allow a bounded function
of the pair. For summation scales in sets of logarithmic
density one, Tao and Ter\"av\"ainen \cite[Theorem~1.7]{TT}
obtain asymptotics for equal counts and Andreevski
\cite[Theorem~1.1]{Andreevski} gives a joint local limit
theorem. For the multivariate
Erd\H{o}s--Kac problem on Beatty sequences see Yip \cite{Yip}.
For quadratic values $Q(n,m)$, the author studied the
full counts and the ordered prime factors for almost all
lines in a growing range of $m$ \cite{Forms}. In particular
that result allows a fixed line to be exceptional.

Our averaging variable is the prime cutoff. This distinction
allows nonlinear polynomial values and leaves the full count
at a single threshold outside the local asymptotics.
Section~\ref{sec:windows} gives relative estimates in
moderate deviations for any growing window at each
threshold separately. The proofs of the main theorems
can proceed directly from \S\ref{sec:coupling} to
\S\ref{sec:poisson}.

\subsect{Plan of proof}
First we couple the lists of prime factors at a nested
sequence of cutoffs. With rapidly decreasing failure
probability, the same integer vector accounts for the
difference between the two counts at every sufficiently
late threshold. This vector can depend on the whole
probabilistic model. That dependence is the main issue
for local limits.

For the model we pass to independent Poisson increments.
The projection of a random variable on a Poisson count has
a Charlier expansion. Components of degree $k$ at thresholds
$j$ and $l$ have a correlation which decays on the scale
$j/k$ near $j$. A first difference in the level of the
count has squared cost of order $(k+1)/j$ on the same
components. The two estimates compensate each other for
$k\ge1$. The degree-zero term changes the mean. Sections
\ref{sec:charlier} and \ref{sec:entropy} make this calculation
in several variables and control large deviations outside
the region of the expansion.

For a bounded weight on $n$, there remains a separate cost
for observing the model at many thresholds. We evaluate it
by the covariance of two visits. This gives
\eqref{eq:weighted}, and the limiting distributions in
Theorem~\ref{th:visits} explain why the weights are optimal.

\section{A relative sieve estimate}\label{sec:arithmetic}

We begin with one family of polynomials. For each prime
$p\le X^B$, take $u_p$ uniform in $\Z_p$ and independent
for different primes. Thus $u_p$ is uniform modulo every
power of $p$ with compatible residues. Set
\[
  A_{ip}=v_p(Q_i(u_p)),\qquad M_p=\max_i A_{ip},\qquad
  \rho_i(p)=\#\{a\bmod p:P_i(a)\equiv0\bmod p\}.
\]
Each independent family uses its own $u_p$, and the
maximum $M_p$ is taken within that family.
Write $\Pp_*$ and $\E_*$ for probabilities and expectations
in this model. A star on a count, as in $Z_t^*$ or $Y_t^*$,
will denote replacement of the actual valuations $a_{ip}$
by $A_{ip}$. We first compare the two laws before conditioning.

\subsect{Local facts}
Uniformly in the shifts, prime and exponent,
\begin{equation}\label{eq:localfacts}
  \Pp_*(M_p\ge k)\ll p^{-k}\quad(k\ge1),\qquad
  \sum_{p\le y}\frac{\rho_i(p)}p=b_i\log\log y+O(1)\quad(y\ge3/2).
\end{equation}
For the first bound, the number of roots of $P_i$ modulo
$p^k$ is bounded independently of $p,k$. Indeed, let
$D_i\ne0$ be an integer in the ideal generated by $P_i,P_i'$
over $\Z[T]$. For $k>2v_p(D_i)$ any root modulo $p^k$
has derivative of valuation at most $v_p(D_i)$. Hensel's
lemma gives a root in $\Z_p$ in the same class modulo
$p^{k-v_p(D_i)}$. The remaining cases at primes dividing
$D_i$ are finite. The roots translate without a change of
cardinality. For the second bound use the prime ideal
theorem in the fixed fields of the irreducible factors
\cite[Theorem~1.1]{HulseMurty}, followed by partial summation.
Any exceptional zero is fixed and strictly below one.
For a root $\theta$ of a factor with leading coefficient $a$,
use the integral generator $a\theta$ in Dedekind's theorem
\cite[Theorem~1]{Conrad}. Away from primes dividing the
indices, leading coefficients, discriminants and pairwise
resultants the roots count the degree-one primes in these fields.
Prime ideals of higher residue degree contribute a
convergent sum of reciprocal norms.

Call a prime good if it is sufficiently large, all the
roots in each polynomial are simple and no two polynomials
in the same family have a common root modulo that prime.
All other primes divide a fixed integer or $R$. We will use
\begin{equation}\label{eq:exceptionalp}
 \sum_{\substack{p>z_t\\p\mid R}}\frac1p\ll \log(2+t),
 \qquad
 \sum_{\substack{p>L^2\\p\mid R}}\frac1p\ll 1/L .
\end{equation}
The second estimate follows from $|R|\le X^{O(1)}$.
When $z_t<L^2$ we have $t>\ell-\log(2\ell)$, and
Mertens' theorem gives $O(\log(2+t))$ for the contribution
below $L^2$. This proves the first estimate.

\subsect{Configurations}
For a configuration $\nu$ of all the valuations at $p\le y$,
write $d(\nu)$ for the product of prime powers with the
maximum exponents, as in \eqref{eq:budget}. We say it is
admissible if $\Pp_*(\nu)>0$.

\begin{lem}\label{lem:relative}
There are positive constants $u_0,c$ such that if
\[
               u_0\le u\le L/\ell,\qquad 3/2\le y\le X^{1/u}
\]
and $\nu$ is admissible with $d(\nu)\le X^{2\kappa}$, then
\begin{equation}\label{eq:sieve}
 \Pp(\nu)=\big(1+O(\exp(-cu\log(2+u)))\big)\Pp_*(\nu).
\end{equation}
The same assertion holds with additional divisibility
conditions. One may require $l\mid\prod_{p>y}p^{\max_i a_{ip}}$
for $l\le X^{\sigma/4}$ with all its prime factors above $y$,
and impose the corresponding condition in the model.
The total mass of configurations with $d(\nu)>X^\kappa$
is $O(\exp(-cu\log(2+u)))$ in either law, without the
additional conditions.
\end{lem}

\begin{proof}
A configuration of zero model probability is impossible
since it is a finite collection of residue conditions. An
impossible additional condition can also be dropped from
consideration. Choose a fixed $p_0$ so that
$g(p)=\Pp_*(M_p>0)\le1/2$ for $p>p_0$. Among primes up to
$y$, first impose the exact residue conditions at $p\le p_0$
and at $p\mid d(\nu)$. The product of the moduli is
$\ll d(\nu)^2$. It remains to avoid a proportion $g(p)$ of
classes at each of the remaining primes. Since
$g(p)\ll1/p$, we have
\begin{equation}\label{eq:celllower}
         \Pp_*(\nu)\gg d(\nu)^{-2} L^{-C_1}.
\end{equation}
If required, the divisibility condition at $l$ costs at
most a further factor $l$ in this lower bound, by taking at
least one class modulo $l$.

Group the primes to be avoided in blocks
$y^{2^{-v-1}}<p\le y^{2^{-v}}$, $v\ge0$. The sum of $g(p)$
in each block is $O(1)$ by Mertens' theorem. If $K_v$ is
the number of primes in that block dividing at least one of
the values, put
\[
  m_v=\lfloor\kappa u/20\rfloor+v,\quad
  U_v=\sum_{a=0}^{2m_v}(-1)^a\binom{K_v}a,\quad
  E_v=\binom{K_v}{2m_v+1}.
\]
The Bonferroni inequalities and telescoping give
\[
  0\le\prod_v U_v-\ind_{\forall v,\,K_v=0}
             \le\sum_v E_v\prod_{w\ne v}U_w.
\]
Only nonempty blocks are used. In the model each block is
avoided with probability bounded below and
$\E_*E_v\le C_2^{2m_v+1}/(2m_v+1)!$. The ratio of the
expectation of $U_v$ to the avoidance probability is at most
$1+O(\E_*E_v)$. By independence across blocks the relative
error of the displayed bounds in the model is
\[
         \ll\sum_{v\ge0}\frac{C_2^{2m_v+1}}{(2m_v+1)!}
                    \ll \exp(-cu\log(2+u)).
\]

On expanding the upper and lower bounds, every monomial
selects a squarefree product $h$ with
\[
         \log h\le\frac Lu\sum_{v\ge0}(2m_v+1)2^{-v}
                   \le\kappa L
\]
for $u_0$ large enough. A fixed $h$ determines its selected
primes, with at most $O(1+\ell)$ choices of distinguished
block in the error. There are at most $X^{\kappa+o(1)}$
monomials including multiplicities. For any one of them
the Chinese remainder theorem gives at most
$O(d(\nu)^2 C_3^{\omega(hl)})$ classes. Here we used the
root bound in \eqref{eq:localfacts}, also for the prime
powers of $l$. Counting each class on the interval costs
one unit of error, and deleting the zeros of the
polynomials changes a probability by $O(X^{-\sigma})$.
Thus the total absolute error in passing to the model is
$\ll d(\nu)^2 X^{\kappa-\sigma+o(1)}$. Relative to
\eqref{eq:celllower} with the possible factor $1/l$, it is
$\ll X^{9\kappa-3\sigma/4+o(1)}$. This is absorbed in
\eqref{eq:sieve}.

To control omitted configurations, put
$\gamma=c_4u\log(2+u)/L$ with $c_4>0$ small enough that
$\gamma\le 1/8$. For any subset of the primes up to $y$,
\begin{equation}\label{eq:rankin}
 \log\E_*\prod p^{\gamma M_p}
 \ll 1+\sum_{p\le y}\frac{p^\gamma-1}{p}
 \ll 1+(2+u)^{c_4}\log(2+u).
\end{equation}
The higher powers are summable by \eqref{eq:localfacts}.
Use $p^\gamma-1\le\gamma p^\gamma\log p$ and
$\sum_{p\le y}(\log p)/p\ll\log y$ for the last bound.
Markov's inequality at $X^\kappa$ gives the asserted
tail in the model. Sum \eqref{eq:sieve} for
$d(\nu)\le X^\kappa$ and take complements to get the
same tail in the actual law.
\end{proof}

\subsect{Conditioning}
Use Lemma~\ref{lem:relative} first with $y=z_M$ and
$u=\min(e^M,L/\ell)$. For every admissible $\conf$
in \eqref{eq:budget},
\begin{equation}\label{eq:condition}
 \frac{\Pp(\conf)}{\Pp_*(\conf)}
      =1+O\left(\exp(-c\min(M e^M,L))\right).
\end{equation}
This proves the assertion of existence in \S\ref{sec:results}.
From now on all probabilities are conditional on $\conf$
when it is prescribed. In the model the law at primes
above $z_M$ is unchanged. For example, the divisibility
version of the lemma gives
\begin{equation}\label{eq:divisor}
     \Pp\left(l\mid\prod_{p>z_M}p^{\max_i a_{ip}}\right)
        \ll C_5^{\omega(l)}/l
\end{equation}
in one family for $l\le X^{\sigma/4}$ supported on primes
above $z_M$. In this and subsequent finite products of
valuations we stop at $X^B$.

For $u_0\le u\le2M^2$, put $y_u=X^{1/u}$, with the
subscript $u$ reserved for the sieve parameter in $y_u$.
A cell at scale $u$ specifies all valuations in
$z_M<p\le y_u$. Its product $d_u$ is defined as in
\eqref{eq:budget}, over just this range. If
$d_u\le X^\kappa$ in a family, the combined configuration
has product at most $X^{2\kappa}$. By \eqref{eq:sieve}
and \eqref{eq:condition} the probabilities $P_u(a)$ and
$P_u^*(a)$ of a cell $a$ in this family satisfy
\begin{equation}\label{eq:conditionalcell}
      |P_u(a)-P_u^*(a)|
           \ll \exp(-cu\log(2+u))P_u^*(a)
            \qquad(d_u\le X^\kappa).
\end{equation}
Here $2M^2\le L/\ell$ for $X$ large. This estimate is
relative even when the prescribed configuration is rare.

\section{One coupling for all thresholds}\label{sec:coupling}

The discrepancy of the two lists of valuations is
\[
          D=\sum_{i=1}^r\sum_{z_M<p\le X^B}|a_{ip}-A_{ip}|.
\]
It bounds the $\ell^1$ distance between $Z_t$ and $Z_t^*$
for every $t$. We will also use an exponential change of
measure in the model. For the projection in
\eqref{eq:matrix} set
\begin{equation}\label{eq:cumulants}
 K_t(v)=\log\E_*\exp(v\cdot Y_t^*),\qquad
 \Psi(v)=\sum_i b_i(\exp(v\cdot\alpha_i)-1).
\end{equation}
Fix $z_{\min}\ge3/2$ and let $p_0$ be the first prime above
$z_{\min}$. Consider $t$ with $z_t\ge z_{\min}$ and $v$ in a compact
set $\cK$ in the open region
\begin{equation}\label{eq:region}
  \Lambda(v):=\sum_{i:\,f_i(k)=k\ \text{for all } k}
                        (v\cdot\alpha_i)_+<\log p_0.
\end{equation}
Any fixed compact set is allowed when $z_t\to\infty$,
by increasing $z_{\min}$ first. There is also no restriction
on the compact set if all counts use $\omega$.

\begin{prop}\label{prop:couple}
There is a coupling of the actual integers and the product
model, independent of $t,A,f_i,v$, with the following
properties. For $0\le h\le M^2$,
\begin{equation}\label{eq:dtail}
  \Pp(D\ge h)\ll \exp(-c h\log(2+h)).
\end{equation}
For $t$ sufficiently large,
\begin{equation}\label{eq:sameshift}
 \Pp(Z_t-Z_t^*\ne Z_M-Z_M^*)\ll\exp(-c t^2\log(2+t)).
\end{equation}
For $0\le h\le t^2$, $v\in\cK$, and $B_t=Y_t^*$,
\begin{equation}\label{eq:tiltlocal}
 \Pp(B_t=k,\ D\ge h)
      \ll t^{-s}\exp\{K_t(v)-v\cdot k-c h\log(2+h)\}
                      \qquad(k\in\Z^d).
\end{equation}
The same holds for $B_t=Y_t$ and $|k|\le C_0 t$,
with $C_0$ fixed. For $v=0$ it holds for both variables
and every $k$. Constants in the tilted estimates may
depend on $z_{\min},\cK,C_0$.
\end{prop}

Throughout, $|\cdot|$ on a real vector denotes its Euclidean
norm. Positive constants $c$ may decrease between estimates.

\subsect{Matching the cells}
Use the scales $u=u_0,2u_0,4u_0,\ldots$ up to the first
one at least $M^2$. The partitions into cells from
\S\ref{sec:arithmetic} are nested, from fine to coarse.
Within each finest cell match the smaller of the two masses.
At the next scale match in each cell the smaller of the
remaining masses, and continue to the trivial partition.
Each pair matched at a given step comes from different
children of its cell if that cell has children. Indeed at
most one law retained positive mass in any child. This
procedure also works on countable sets of cells, by using
the product of the normalized restrictions for each matched
mass. Complete the variables on the two sides according to
their conditional laws in the finest cells.

Use independent couplings for different families. In each
family, if $E_u'$ denotes disagreement on its cell at $u$,
we have the exact identity
\begin{equation}\label{eq:defect}
       \Pp(E_u',\ a^*=a)=(P_u^*(a)-P_u(a))_+ ,
\end{equation}
where $a^*$ is the cell of the model. Let $E_u$ be the
union of disagreements over the families. On a cell with
$d_u>X^\kappa$ we can bound the right side of
\eqref{eq:defect} by $P_u^*(a)$. This direction of the
difference lets us use the model alone for large products.

By \eqref{eq:rankin}, \eqref{eq:conditionalcell} and
\eqref{eq:defect},
\begin{equation}\label{eq:Eun}
       \Pp(E_u)\ll\exp(-cu\log(2+u)).
\end{equation}
At the first $u\ge t^2$ we have $y_u\ge z_t$ for $t$
large. Agreement up to $y_u$ gives
$Z_t-Z_t^*=Z_M-Z_M^*$, proving \eqref{eq:sameshift}.

\subsect{Model estimates}
Write $\Pp_v$ for the law on the coupling space with
density $\exp(v\cdot Y_t^*-K_t(v))$. Its marginal in the
model is still a product over primes. For $u_0\le u\le2t^2$
put
\begin{align*}
   S_u&=\sum_{z_t<p\le y_u}\sum_i\alpha_i f_i(A_{ip}),\\
   T_u&=\sum_{y_u<p\le X^B}\sum_i A_{ip},\qquad
   d_u^*=\prod_{z_M<p\le y_u}p^{M_p}.
\end{align*}
The product $d_u^*$ is taken in one specified family.
We claim that
\begin{align}
  \Pp_v(S_u=x)&\ll t^{-s},\label{eq:atoma}\\
  \Pp_v(S_u=x,\ d_u^*>X^\kappa)&\ll
                   t^{-s}\exp(-cu\log(2+u)),\label{eq:atomb}\\
  \Pp_v(T_u>u)&\ll\exp(-cu\log(2+u)).\label{eq:atomc}
\end{align}
Equation \eqref{eq:atomb} also holds with the restriction
$S_u=x$ and the factor $t^{-s}$ both removed.

In the stated region the model has all the required
exponential moments. At primes above $z_t$ the multiplier
in one family is bounded by $C\exp(\Lambda(v)M_p)$, and
at smaller primes it is one. At any bounded prime the
normalizing factor is bounded away from zero uniformly in
the shifts, since \eqref{eq:localfacts} gives positive
probability of a bounded $M_p$. For $p$ large,
$\Pp_v(M_p=a)\ll C_1^a p^{-a}$ for $a\ge1$.
It follows that \eqref{eq:rankin} holds also under $\Pp_v$,
with a sufficiently small $c_4$ there. For $T_u$ choose
$0<c_5<1/(4r)$. The primes above $y_u$ exceed any fixed
power of $2+u$ for large $X$, and the sum of their
reciprocals up to $X^B$ is $O(\log(2+u))$. Hence
\[
 \log\E_v\exp\{c_5\log(2+u)T_u\}
            \ll (2+u)^{r c_5}\log(2+u).
\]
This gives \eqref{eq:atomc}. The contribution of these
primes to $K_t(v)$ is $O(\log(2+u))$.

For the atom estimates, use either $\Pp_v$ or the same
law with the further density
$(d_u^*)^\gamma/\E_v(d_u^*)^\gamma$ as in
\eqref{eq:rankin}. At each good prime in $(z_t,y_u]$ we
can select the event of no root, of probability $\gg1$,
and the event of a simple valuation of exactly one in the
$i$th coordinate only, of probability $\gg\rho_i(p)/p$.
The local normalizations remain bounded since
$\gamma\le1/8$. Using an independent copy to bound the
squared modulus of the characteristic function, we get
on $[-\pi,\pi]^d$
\begin{equation}\label{eq:characteristic}
  |\E\exp(\ii\theta\cdot S_u)|
   \le \exp\left(-c t\sum_i\sin^2(\theta\cdot\alpha_i/2)\right)
   \le\exp(-c' t|\theta|^2)
\end{equation}
under either probability. Indeed, the good primes in
this interval contribute
$b_i(t-\log u)+O(\log(2+t))$ to the sum of $\rho_i(p)/p$
by \eqref{eq:localfacts} and \eqref{eq:exceptionalp}.
For the last inequality, express each standard basis
vector as an integer combination of the $\alpha_i$ and
use the triangle inequality on the unit circle.
Fourier inversion gives \eqref{eq:atoma} and its version
with the extra density. Applying \eqref{eq:rankin} and
Markov's inequality to the latter proves
\eqref{eq:atomb}.

\subsect{Completion of the coupling estimate}
First use only the density
$\exp(v\cdot S_u)/\E_*\exp(v\cdot S_u)$. Under this law,
\[
  \Pp_{\le y_u,v}(E_u,\ S_u=x)
                     \ll t^{-s}\exp(-cu\log(2+u)).
\]
To see this apply \eqref{eq:defect} in a family in
disagreement, multiply by the model probabilities of the
other families, and sum over joint cells after imposing
$S_u=x$. Use \eqref{eq:conditionalcell} and
\eqref{eq:atoma} for $d_u^*\le X^\kappa$, and
\eqref{eq:atomb} otherwise. This also proves the version
with no level restriction and no factor $t^{-s}$.

On $T_u\le u$, passing to the full density of $\Pp_v$
costs at most $\exp(O(u))$, by the estimate for the large
prime part of $K_t(v)$. The condition $Y_t^*=k$ then
allows $O((1+u)^d)$ possibilities for $S_u$. For $T_u>u$
we discard the disagreement condition and apply
\eqref{eq:atoma} and \eqref{eq:atomc} by independence
of the two parts in the model. We obtain
\begin{equation}\label{eq:badlevel}
 \Pp_v\big(Y_t^*=k,\ E_u\cup\{T_u>u\}\big)
         \ll t^{-s}\exp(-cu\log(2+u)).
\end{equation}
The same bound holds without the level and the factor
$t^{-s}$. Keeping the two changes of measure separate
avoids any independence assumption between the large
prime part of the model and the event of disagreement.

On the complementary event, $D\le (1+rB)u$, since each
actual value has at most $Bu$ prime factors above $y_u$.
For $h$ large choose a dyadic scale in the construction
with $(1+rB)u<h\le2(1+rB)u$. For bounded $h$, apply
\eqref{eq:atoma} at $u_0$ and use independence in the
model. It follows that
\begin{equation}\label{eq:tilttail}
       \Pp_v(D\ge h)\ll \exp(-c h\log(2+h))
                          \qquad(0\le h\le t^2)
\end{equation}
and that the same estimate with the extra factor $t^{-s}$
holds jointly with $Y_t^*=k$. Undoing the tilt gives
\eqref{eq:tiltlocal} for $Y_t^*$.
Taking $t=M,v=0$ in \eqref{eq:tilttail} gives
\eqref{eq:dtail}.

If $D=l$ and $Y_t=k$, the model level is at distance
$\ll l$ from $k$. Sum the model estimate over these
levels and then over integers $h\le l\le t^2$. The loss
$(1+l)^d\exp(O(l))$ is absorbed by reducing $c$.
For $D>t^2$, \eqref{eq:dtail} suffices since
$K_t(v)=O(t)$ and either $|k|\le C_0 t$ or $v=0$.
This proves Proposition~\ref{prop:couple}.

\subsect{Cumulants and moments}
We record consequences for later use. Uniformly for
$v\in\cK$,
\begin{equation}\label{eq:cum}
  K_t(v)=t\Psi(v)+O(\log(2+t)),\qquad
                  K_t'(0)=tm+O(1).
\end{equation}
The first estimate holds through three derivatives and
its error is $O(1)$ for $z_t\ge L^2$. At a good prime the
logarithm of the local factor is
\[
           \sum_i\frac{\rho_i(p)}p(\exp(v\cdot\alpha_i)-1)
                          +O(p^{-2}).
\]
At a sufficiently large exceptional prime it is $O(1/p)$.
These estimates hold on a small complex neighborhood of
$\cK$, locally choosing the branch real at real $v$. At
bounded primes this follows from the moment and lower
bounds above. Sum using \eqref{eq:localfacts} and
\eqref{eq:exceptionalp}. For the first derivative at zero,
the marginal probabilities alone suffice.

For each fixed $a>0$, \eqref{eq:dtail} gives
\begin{equation}\label{eq:Dmoment}
                      \E D^a\ll_a1 .
\end{equation}
Indeed, on $D>M^2$ use Cauchy--Schwarz, the deterministic
bound $r B e^M$ on the total actual multiplicity, and
the model moment of order $2a$, which is $O_a((1+M)^{2a})$
by the exponential bound at parameter $1/M$.
In particular, for $\delta>0$ fixed,
\begin{align}
  \mu_t&=t(b_i)_i+O(1),\qquad
       \E|Z_t-\mu_t|^4\ll t^2,\label{eq:actualmom}\\
  \Pp(|Z_t-\mu_t|>\delta t)&\ll_\delta e^{-c_\delta t},
       \qquad \sup_k\Pp(Y_t=k)\ll t^{-s}.\label{eq:actualtail}
\end{align}
For the model the centered fourth moment and the tail
bound follow by \eqref{eq:cum} with the identity
projection, using tilts of order $t^{-1/2}$ and a small
constant, respectively. Use \eqref{eq:Dmoment} and
\eqref{eq:dtail} for the discrepancy, and
\eqref{eq:tiltlocal} at zero for the final estimate.

\section{Short windows and moderate deviations}\label{sec:windows}

We first give estimates for a single threshold. This
section can be read independently of the entropy argument.
The weights defined below retain the effect of coincidences
of roots at primes dividing the resultants.

\subsect{Weights at individual levels}
Use the compact set $\cK$ from \S\ref{sec:coupling}. For
$k/t\in\nabla\Psi(\cK)$ let $v_k$ solve
$\nabla\Psi(v_k)=k/t$. This solution is unique since
$\Psi''(v)$ is positive definite, by the rank of $A$.
Define
\begin{equation}\label{eq:saddle}
    H_t(k)=
      \frac{\exp(K_t(v_k)-v_k\cdot k)}
           {(2\pi t)^{s}\sqrt{\det\Psi''(v_k)}} .
\end{equation}
For a set $\cR$ of such levels, let $\partial\cR$ consist
of its points with a lattice neighbor at distance one
outside $\cR$.

\begin{thm}\label{th:windows}
Uniformly at these levels, for $t$ sufficiently large,
\begin{align}
  \Pp_*(Y_t^*=k)&=H_t(k)(1+O(t^{-1/2})),\label{eq:localmodel}\\
  \Pp(Y_t=k)&\ll H_t(k)\ll\Pp(|Y_t-k|\le C_1)\label{eq:twosides}
\end{align}
for a fixed $C_1$. Also,
\begin{equation}\label{eq:boundary}
 \left|\Pp(Y_t\in\cR)-\sum_{k\in\cR} H_t(k)\right|
 \ll t^{-1/2}\sum_{k\in\cR}H_t(k)+\sum_{k\in\partial\cR}H_t(k).
\end{equation}
In particular, take $\cK$ to be a compact neighborhood
of zero, and $\cR$ a lattice box with $w_i$ levels in
direction $i$. If $\eta=\sup_{k\in\cR}|k/t-m|$ is small enough,
\begin{equation}\label{eq:mod}
  \Pp(Y_t\in\cR)=\left(1+O\left(\eta+t^{-1/2}+
                         \sum_{i=1}^{d} w_i^{-1}\right)\right)
                          \sum_{k\in\cR}H_t(k).
\end{equation}
Replacing $K_t(v_k)$ by $t\Psi(v_k)$ costs a further
relative error $O(\eta+\eta^2\log(2+t))$ when
$\eta^2\log(2+t)\le1$. For $z_t\ge L^2$ the additional
relative error is $O(\eta)$.
\end{thm}

For instance, take the difference of two counts with
$b_1=b_2=b$. In the version with $t\Psi$ the weight is
\[
  \frac{\exp(-k v_k+2bt(\cosh v_k-1))}
       {\sqrt{4\pi bt\cosh v_k}},\qquad
             v_k=\operatorname{arsinh}\frac{k}{2bt}.
\]
It gives a relative asymptotic for the interval of
$\lfloor\log\log t\rfloor$ integers starting at
$\lfloor t^{9/10}\rfloor$. The probability there is
smaller than any negative power of $t$.

\begin{proof}
Under $\Pp_{v_k}$, the vector $Y_t^*$ has mean
$K_t'(v_k)=k+O(\log(2+t))$ and covariance
$K_t''(v_k)=t\Psi''(v_k)+O(\log(2+t))$. In a fixed
neighborhood of zero, its characteristic function is
\[
  \exp\left(\ii\theta\cdot K_t'(v_k)
       -\tfrac12\theta^{\tran} K_t''(v_k)\theta+O(t|\theta|^3)\right)
\]
by \eqref{eq:cum}. Omitting the cubic error in the
exponent costs
\[
    \ll\int_{\R^d} t|\theta|^3 e^{-c t|\theta|^2}\dd\theta
                      \ll t^{-s-1/2}
\]
in Fourier inversion, taking the neighborhood small
enough. Outside it apply \eqref{eq:characteristic} at $u_0$
and use independence. Retaining the shifted mean in the
Gaussian integral gives a relative factor
$1+O((\log(2+t))^2/t)$ at $k$. Replacing the determinant
costs a relative $O(\log(2+t)/t)$. Undoing the tilt proves
\eqref{eq:localmodel}.

The first inequality of \eqref{eq:twosides} follows
from \eqref{eq:tiltlocal}. By the same estimate,
$\Pp(Y_t^*=k,D>h)\ll H_t(k)\exp(-c h\log(2+h))$
for any fixed $h$ and sufficiently large $t$.
Choose $h$ large enough to retain at least $H_t(k)/2$
within bounded distance of $k$.

If exactly one of $Y_t,Y_t^*$ belongs to $\cR$, a lattice
path of length $O(D)$ between them visits $\partial\cR$.
For each such point $k$ and $1\le l=D\le t^2$, the model
level is one of $O((1+l)^d)$ possibilities at distance
$O(l)$ from $k$. In \eqref{eq:tiltlocal} use $v=v_k$
for all these levels. Summing over $l$ costs $O(H_t(k))$
because the loss $\exp(O(l))$ is absorbed in the tail.
For $D>t^2$, \eqref{eq:dtail} suffices since any single
$H_t(k)$ under consideration is at least $\exp(-O(t))$.
Summing \eqref{eq:localmodel} proves \eqref{eq:boundary}.

Near $m$ one has $|v_k|\ll\eta$. Extend $H_t$ to real
arguments. Differentiating \eqref{eq:saddle} and using
\eqref{eq:cum} gives
\[
              \nabla_k\log H_t(k)=-v_k+O(\log(2+t)/t).
\]
On each fiber parallel to the $i$th axis, sum from
either endpoint a geometric progression of ratio
$\exp(-C(\eta+\log(2+t)/t))$. The fraction at that
endpoint is $O(w_i^{-1}+\eta+\log(2+t)/t)$.
This proves \eqref{eq:mod}. For the replacement of $K_t$
use \eqref{eq:cum} through two derivatives, its improved
first derivative at zero, and $K_t(0)=\Psi(0)=0$.
\end{proof}

\subsect{Exponential moments}
We include the restriction needed to compare exponential
moments in the presence of very large prime powers.

\begin{prop}\label{prop:mgf}
Suppose that
\begin{equation}\label{eq:tiltcond}
            \max_{v\in\cK}\Lambda(v)<\frac{\sigma}{16rB}\log p_0.
\end{equation}
Then \eqref{eq:tiltlocal} holds for $Y_t$ at all $k$, and
\begin{equation}\label{eq:mgf}
          \log\E\exp(v\cdot Y_t)=K_t(v)+O(|v|).
\end{equation}
In particular, without any further hypothesis,
\begin{equation}\label{eq:gausstail}
  \Pp(Y_t=k)\ll t^{-s}
       \exp\left(-c\min\left(\frac{|k-tm|^2}t,|k-tm|\right)\right).
\end{equation}
\end{prop}

\begin{proof}
First work in one family and put
$D_0=\prod_{p>z_t}p^{\max_i a_{ip}}\le X^{rB}$.
For $J=\Omega(D_0)$ the product $l$ of the smallest
$\lfloor\sigma J/(4rB)\rfloor$ prime factors with
multiplicity is at most $X^{\sigma/4}$, by comparing
averages of logarithms. Hence
\[
  \exp(4\Lambda(v) J)
         \ll\exp\big(16rB\Lambda(v)\Omega(l)/\sigma\big).
\]
Summing over the possible $l$ by \eqref{eq:divisor} gives
\[
   \E\exp(4\Lambda(v)J)
     \ll\prod_{z_t<p\le X^B}
     \left(1+C_5\sum_{a\ge1}
          \left(\frac{\exp(16rB\Lambda(v)/\sigma)}p\right)^a\right)
                \le\exp(O(t)).
\]
For $\omega(D_0)$ the same argument on the radical restricts
the inner sum to $a=1$, so $\E\exp(C_6\omega(D_0))\le\exp(O(t))$
for any fixed $C_6$. By Cauchy--Schwarz and independence
across families, $\E\exp(2v\cdot Y_t)\le\exp(O(t))$.
The corresponding model bound follows from
\eqref{eq:tiltcond}. For both $B_t=Y_t,Y_t^*$,
H\"older with exponents $2,4,4$, \eqref{eq:Dmoment}
and \eqref{eq:dtail} give
\[
   \E\left[(1+D)\exp(v\cdot B_t)\ind_{D>t^2}\right]
                  \ll\exp(K_t(v)-c t^2\log(2+t)).
\]
This handles the part with $D>t^2$ in
\eqref{eq:tiltlocal} without restricting $k$.

On $D\le t^2$, the expectation under $\Pp_v$ of
$|\exp(v\cdot(Y_t-Y_t^*))-1|$ restricted to this event
is $O(|v|)$ by \eqref{eq:tilttail}. On the complement
use the preceding tail bound and
\[
 |\exp(v\cdot Y_t)-\exp(v\cdot Y_t^*)|
      \le C |v|D(\exp(v\cdot Y_t)+\exp(v\cdot Y_t^*)).
\]
The ratio of the two exponential moments is $1+O(|v|)$.
It is uniformly bounded below by restricting to $D\le C_7$
with $C_7$ large enough in \eqref{eq:tilttail}.
Taking logarithms proves \eqref{eq:mgf}. Finally,
\eqref{eq:tiltcond} always holds on a small ball about zero.
There $K_t(v)-tm\cdot v\ll |v|+t|v|^2$ by \eqref{eq:cum}.
In \eqref{eq:tiltlocal} take $v$ directed along $k-tm$,
with norm a small constant times $\min(1,|k-tm|/t)$,
or zero if $k=tm$. This proves \eqref{eq:gausstail}.
\end{proof}

\section{Independent increments above the cutoff}\label{sec:poisson}

We construct the Poisson process used in the rest of the
paper. The time parameters of its coordinates may differ.
The upper limit of the arithmetic factorization is $X^B$
throughout.

\begin{lem}\label{lem:poisson}
Extend the coupling of Proposition~\ref{prop:couple} so as
to carry vectors $N_j$ of independent Poisson variables of
parameters
\[
           \tau_{ij}=\sum_{z_j<p\le X^B}\frac{\rho_i(p)}p
                         =b_i j+O(1).
\]
The process has independent increments. There is a single
random vector $U\in\Z^r$ for which
\begin{align}
  \Pp(U=w)&\ll\exp(-c|w|\log(2+|w|)),\label{eq:shiftlaw}\\
  \Pp(Z_j\ne N_j+U)&\le\epsilon_j,\qquad
       \sum_{j\in\cJ}\sqrt{\epsilon_j}\ll1.\label{eq:shifterr}
\end{align}
For $z_j\ge L^2$ we may take
$\epsilon_j\ll\exp(-c j^2\log(2+j))+1/L$.
\end{lem}

\begin{proof}
At every prime couple the model vector
$(f_i(A_{ip}))_i$ to independent Poisson coordinates of
parameters $\rho_i(p)/p$. At a good prime the probability
of disagreement in a maximal coupling is $O(p^{-2})$.
Indeed, a single simple valuation occurs in coordinate $i$
only with probability $\rho_i(p)/p+O(p^{-2})$, and the
probability of any more complicated occurrence is
$O(p^{-2})$ in either law. At other primes the probability
of disagreement is $O(1/p)$, with the implied constant
accounting for the bounded primes. Use independent
auxiliary randomness at the different primes to sample the
Poisson vectors given the model. The sum over $p>z_j$
is $N_j$. These sums have the required independent
increments, and the formula for the means follows from
\eqref{eq:localfacts}.

Put $U=Z_M-Z_M^*$ if $D\le M^2$, and zero otherwise.
The truncation is used only to define $U$. It allows
\eqref{eq:dtail} to give \eqref{eq:shiftlaw} on the entire
lattice without requiring an estimate beyond its range.
By \eqref{eq:sameshift} the remaining failure probability
at $j$ is bounded by the sum of the local discrepancies
above $z_j$, together with $O(\exp(-c j^2\log(2+j)))$.
Use \eqref{eq:exceptionalp} for $z_j\ge L^2$. If $|R|$
is bounded, the sum of the local discrepancies is
$O(1/z_j)$, uniformly also for smaller $z_j$, by enlarging
the constant at bounded primes. Since $z_{j-1}=z_j^e$,
the square roots of these errors have bounded sum.
\end{proof}

All subsequent uses of $N_j$ allow dependence on $U$.
This matters even for the last bit of the last count. In
an abstract example with $r=1$, let $N_j$ have independent
Poisson increments and means $j$ and let $U=N_M\bmod 2$
for an integer $M$. The variables $N_j+U$ are within one
of the original process at every time. The last one is
always even.

\subsect{Local estimates for the projected process}
Put $Y_j^\circ=A N_j$ and set $Y_0^\circ=0$.
Let $p_{j,l}^\circ$ denote the mass function of
$Y_l^\circ-Y_j^\circ$ for $0\le j<l$ and $l-j\ge1$.
For $u=l-j$ we have
\begin{align}
 \sup_k p_{j,l}^\circ(k)&\ll u^{-s},\label{eq:pcmax}\\
 \sup_k |p_{j,l}^\circ(k+w)-p_{j,l}^\circ(k)|
                     &\ll |w|u^{-s-1/2},\label{eq:pclip}\\
 p_{j,l}^\circ(k)&=u^{-s}(G_u(k)+O(u^{-1/2})),\label{eq:pcllt}\\
 p_{j,l}^\circ(k)&\ll u^{-s}\exp(-c|k-um|/\sqrt u).
                                                      \label{eq:pctail}
\end{align}
These estimates apply to the projection of any product
of Poisson variables with parameters $b_i u+O(1)$.
For bounded $u$ the first three follow by adjusting
constants and the last by an exponential moment. In
general the logarithm of the characteristic function is
\[
           \sum_i (b_i u+O(1))
                     (\exp(\ii\theta\cdot\alpha_i)-1).
\]
By surjectivity the modulus of the characteristic function
is $\ll\exp(-c u|\theta|^2)$ on $[-\pi,\pi]^d$. Integrate
directly for \eqref{eq:pcmax}, and with the factor
$|\exp(\ii\theta\cdot w)-1|\le |w||\theta|$ for
\eqref{eq:pclip}. On a fixed small ball, the error on
subtracting the Gaussian characteristic function with mean
$um$ and covariance $uV$ is
\[
       O\big((|\theta|+|\theta|^2+u|\theta|^3)
                                    \exp(-c u|\theta|^2)\big).
\]
The integrated error is $O(u^{-s-1/2})$, proving
\eqref{eq:pcllt}. For \eqref{eq:pctail} tilt by a vector
of length $c/\sqrt u$ directed along $k-um$. The modulus
of the new characteristic function has the same bound,
and the exponential moment after centering at $um$ is
bounded.

\subsect{A small normalization issue}
For the arithmetic applications one could replace the
time parameters $\tau_{ij}$ by a linear function to within
$O(1)$. Keeping the actual parameters has the advantage that
we can sum errors without a weight. Later we shall compare
$q_{\tau_j}$ first with $q_{\tau_j+\E U}$ and then use the
minimizing property of $q_{\mu_j}$. We always take $j$
larger than a fixed $j_0$ when positive parameters comparable
to $j$ are required. The indices below $j_0$ cost a bounded
amount, since $Z_{j,i}\le B e^{j_0}$ there.

\section{A quadratic estimate for Charlier expansions}\label{sec:charlier}

We now use only the independent increments of $N_j$
and the relations $\tau_{ij}=b_i j+O(1)$. For clarity we
state the projection estimate on any probability space
carrying this process. In particular a random variable
being projected can depend on the entire process and on
additional randomness.

For background on Charlier expansions in Poisson
approximation see Zacharovas and Hwang \cite{ZH}.
The relation of Poisson processes to time-space harmonic
polynomials is discussed by Di Nardo and Oliva \cite{DO}.
Conditioning a Poisson count on a later count amounts
to binomial thinning. For connections between thinning
and entropy see Harremo\"es, Johnson and Kontoyiannis
\cite{HJK}. We will need an estimate summed over observation
times, with a weight depending on the polynomial degree.

\subsect{Orthogonal polynomials}
For a scalar $\tau>0$ define the normalized Charlier
polynomials by
\begin{equation}\label{eq:gen}
 e^{-\sqrt\tau z}(1+z/\sqrt\tau)^x
        =\sum_{k\ge0}C_k(x;\tau)\frac{z^k}{\sqrt{k!}} .
\end{equation}
For a multi-index $\alpha\in\Z_{\ge0}^r$ write
$|\alpha|_1=\sum_i\alpha_i$ and take $C_\alpha$ to be
the product in the respective coordinates. For $j_0\le j\le l$
the joint orthogonality identity is
\begin{equation}\label{eq:chcorr}
 \E C_\alpha(N_j;\tau_j) C_\beta(N_l;\tau_l)
        =\ind_{\alpha=\beta}
                 \prod_i(\tau_{ij}/\tau_{il})^{\alpha_i/2}.
\end{equation}
In one coordinate the expected product of the generating
functions is $\exp(zw\sqrt{\tau_{ij}/\tau_{il}})$ by
independent increments. This gives \eqref{eq:chcorr} by
multiplication. At each fixed time the polynomials are
complete in $\ell^2(q_{\tau_j})$. If a square-integrable
function is orthogonal to all of them, its expectation
against the product of \eqref{eq:gen} is identically zero,
with convergence on compact sets by Cauchy--Schwarz.
Replacing $1+z_i/\sqrt{\tau_{ij}}$ by the new variable $u_i$
shows that the generating function of the masses
$q_{\tau_j}(x)$ times this function vanishes. All its
coefficients are zero.

\begin{lem}\label{lem:chaos}
For any complex random variable $F$ of finite second moment
set
\[
             a_{j,\alpha}=\E F C_\alpha(N_j;\tau_j).
\]
Then
\begin{equation}\label{eq:chaos}
 \sum_{j_0\le j\le M}\sum_{\alpha\ne0}
       \min(1,|\alpha|_1/j)|a_{j,\alpha}|^2\ll\E|F|^2.
\end{equation}
\end{lem}

\begin{proof}
Fix $\alpha\ne0$ and let $k=|\alpha|_1$, $w_l=\min(1,k/l)$.
Write $K_{jl}$ for the inner product in \eqref{eq:chcorr}
with $\beta=\alpha$. We first bound
\begin{equation}\label{eq:chrow}
                   \sup_j\sum_{l\ge j_0} w_l K_{jl}\ll1
\end{equation}
uniformly in $\alpha$. For $j/2\le l\le2j$, apart from
$O(1)$ neighbors of $j$, the mean in each coordinate grows
by at least a constant times $|l-j|$ between the earlier
and later times. Thus $K_{jl}\le\exp(-c k|j-l|/j)$.
The geometric sum $O(1+j/k)$ is multiplied by
$O(\min(1,k/j))$. For the other $l$, taking $j_0$
sufficiently large gives
\[
      K_{jl}\le(\min(j,l)/\max(j,l))^{c k}.
\]
On each range with $\max(j,l)/\min(j,l)\in[2^v,2^{v+1})$,
$v\ge1$, the sum in \eqref{eq:chrow} is $O(k2^{-c k v})$.
This proves \eqref{eq:chrow}.

For any finite sequence $(u_j)$, symmetry and
$2|u_j u_l|\le |u_j|^2+|u_l|^2$ now give
\[
   \E\left|\sum_j w_j u_j C_\alpha(N_j;\tau_j)\right|^2
                         \ll\sum_j w_j |u_j|^2 .
\]
By \eqref{eq:chcorr} the spans for different $\alpha$ are
orthogonal even at distinct times. Sum these estimates over
a finite collection of multi-indices, with coefficients
allowed to vary with $\alpha$. Duality and monotone
convergence give \eqref{eq:chaos}.
\end{proof}

\subsect{First differences}
Extend measures on the nonnegative lattice by zero to
$\Z^r$. For the standard basis vectors $e_i$, use
$\Delta_i h(x)=h(x-e_i)-h(x)$. The identities
\begin{equation}\label{eq:raise}
 \Delta_i(q_\tau C_\alpha)
       =\sqrt{\frac{\alpha_i+1}{\tau_i}}\,q_\tau C_{\alpha+e_i},
   \qquad \Delta_i q_\tau=\partial_{\tau_i}q_\tau
\end{equation}
follow since $\Delta_i$ acts on the generating function
multiplied by $q_\tau$ as $\tau_i^{-1/2}\partial_{z_i}$.
This use of the difference of the weighted polynomial is
convenient for the relative error norm below.

Write $q_j^\circ=q_{\tau_j}$. Fix a small $\delta>0$ such
that every coordinate is comparable to $j$ within
$\ell^\infty$ distance $3\delta j$ of $\tau_j$, for
$j\ge j_0$. Put
\[
   I_j=\{x\in\Z^r:\|x-\tau_j\|_\infty\le\delta j\},
      \qquad h_j(x)=\E[(F-\E F)\ind_{N_j=x}].
\]

\begin{lem}\label{lem:diff}
Uniformly for integer $w\in\Z^r$,
\begin{equation}\label{eq:centdiff}
 \sum_{\substack{j_0\le j\le M\\\|w\|_1\le\delta j}}
    \sum_{x\in I_j}
       \frac{|h_j(x-w)-h_j(x)|^2}{q_j^\circ(x)}
             \ll\exp(C_1\|w\|_1)\E|F|^2.
\end{equation}
\end{lem}

\begin{proof}
The Charlier expansion of $h_j/q_j^\circ$ has coefficients
$a_{j,\alpha}$ for $\alpha\ne0$, and its constant coefficient
vanishes. Split the expansion at $|\alpha|_1=j$ and denote
the two parts after multiplication by $q_j^\circ$ by
$h_j^-$ and $h_j^+$. By \eqref{eq:raise},
\[
  \sum_{x\ge0}\frac{|\Delta_i h_j^-(x)|^2}{q_j^\circ(x)}
     =\sum_{1\le|\alpha|_1\le j}
           \frac{\alpha_i+1}{\tau_{ij}}|a_{j,\alpha}|^2
     \ll\sum_{1\le|\alpha|_1\le j}\frac{|\alpha|_1}j|a_{j,\alpha}|^2 .
\]
For the higher degrees restrict the left side to the box
of radius $2\delta j$ about $\tau_j$. In this box the
neighboring mass ratio $q_j^\circ(x-e_i)/q_j^\circ(x)
=x_i/\tau_{ij}$ is bounded. The squared norm of the
difference there is consequently
$\ll\sum_{|\alpha|_1>j}|a_{j,\alpha}|^2$ by orthogonality.
For either orientation of a unit step, the same estimates
hold on the smaller box after translating. Telescope along
a path of length $\|w\|_1$. Every intermediate ratio of
masses to the starting mass is at most
$\exp(O(\|w\|_1))$. Apply Lemma~\ref{lem:chaos} to the
resulting sum, absorbing the polynomial loss in $\|w\|_1$
in the exponential.
\end{proof}

The absence of degree zero in \eqref{eq:centdiff} is
essential. For $q_j^\circ$ alone the squared norm over the
full lattice of $\Delta_i q_j^\circ$ with weight $1/q_j^\circ$
is $1/\tau_{ij}$, by \eqref{eq:raise}. Its sum over $j$
diverges.

\section{The mean correction and relative entropy}\label{sec:entropy}

For $|F|\le1$ on the coupling space, put $\xi_i=\E(F U_i)$
and define a signed or complex measure
\begin{equation}\label{eq:remainder}
 R_{j,F}(x)=\E F\ind_{Z_j=x}-\E F\ind_{N_j=x}
                          -\sum_i \xi_i\Delta_i q_j^\circ(x).
\end{equation}
The same $F$ is used at every index. In the case $F=1$ the
last term is the first variation of the Poisson law in the
direction $\E U$.

\begin{prop}\label{prop:remainder}
For $j\in\cJ$, $j\ge j_0$, there is a decomposition
$R_{j,F}=A_{j,F}+B_{j,F}$ on the full lattice with
$A_{j,F}$ supported on $I_j$ and
\begin{equation}\label{eq:remainderbounds}
  \sum_j\sum_{x\in I_j}\frac{|A_{j,F}(x)|^2}{q_j^\circ(x)}\ll1,
         \qquad \sum_j\|B_{j,F}\|_1^{1/2}\ll1 .
\end{equation}
The constants are independent of $F$.
\end{prop}

\begin{proof}
Put the entire contribution outside $I_j$ in $B_{j,F}$.
Its $\ell^1$ norm is exponentially small in $j$, by
\eqref{eq:actualmom}--\eqref{eq:actualtail} and the Poisson
tails. On $I_j$, replace $Z_j$ by $N_j+U$ at a cost in
$\ell^1$ norm of at most $2\epsilon_j$, to be included in
$B_{j,F}$. Write $F_w=F\ind_{U=w}$. For each $j$ the total
cost of omitting the terms $\|w\|_1>\delta j$, including
their parts in $\xi_i$, is $O(\exp(-cj))$ by
\eqref{eq:shiftlaw}. These terms go into $B_{j,F}$ as well.

For each remaining $w$ the difference of the contributions
from $N_j+w$ and $N_j$ for the weight $F_w-\E F_w$ is
controlled by \eqref{eq:centdiff}. Its norm in the first
estimate of \eqref{eq:remainderbounds}, with the square
root taken, is
\[
             \ll\exp(C_1\|w\|_1)\sqrt{\Pp(U=w)}.
\]
The sum over $w$ is bounded by \eqref{eq:shiftlaw}.
For the constant components we need
\begin{equation}\label{eq:secondorder}
 \left(\sum_{x\in I_j}\frac{1}{q_j^\circ(x)}
   \left|q_j^\circ(x-w)-q_j^\circ(x)
                   -\sum_i w_i\Delta_i q_j^\circ(x)\right|^2
       \right)^{1/2}
          \ll \frac{\exp(C_2\|w\|_1)}{j}.
\end{equation}
Each second difference $\Delta_i\Delta_l q_j^\circ$ has
norm $O(1/j)$ in $\ell^2(1/q_j^\circ)$ by \eqref{eq:raise},
also when $i=l$. Telescope along a path as in
Lemma~\ref{lem:diff} and subtract the first difference at
the starting point with the appropriate sign for each step.
For a reversed step the signed first difference is taken
at the other end of the step. The residual is a sum of
$O((1+\|w\|_1)^2)$ translated second differences. Bounding
the ratios of masses along the path proves
\eqref{eq:secondorder}.

Multiplying \eqref{eq:secondorder} by
$|\E F_w|\le\Pp(U=w)$ and summing over $w$ costs $O(1/j)$
in the displayed norm. The sum of the squares over $j$
converges. This proves \eqref{eq:remainderbounds}.
\end{proof}

\subsect{Proof of Theorem~\ref{th:entropy}}
Take $F=1$ and write $\xi=\E U$.
We can replace $q_j^\circ+\sum_i \xi_i\Delta_i q_j^\circ$ by
$q'_j=q_{\tau_j+\xi}$ in the conclusion of
Proposition~\ref{prop:remainder}, increasing $j_0$ if
necessary to keep the parameters positive. Indeed,
\begin{align}
  &\sum_{x\ge0}\frac{\left|q'_j(x)-q_j^\circ(x)
                   -\sum_i \xi_i\Delta_i q_j^\circ(x)\right|^2}
                       {q_j^\circ(x)}\notag\\
  &\hspace{18mm}=
        \exp\left(\sum_i\frac{\xi_i^2}{\tau_{ij}}\right)
                  -1-\sum_i\frac{\xi_i^2}{\tau_{ij}}\ll j^{-2}.
                                                        \label{eq:exactchisq}
\end{align}
This follows by subtracting the terms of degrees zero
and one in the expansion of $q'_j/q_j^\circ$.
Alternatively multiply the one-coordinate Poisson series
directly. The ratio $q'_j/q_j^\circ$ is bounded above and
below on $I_j$, and the terms outside $I_j$ again have
exponentially small mass. Thus $p_j-q'_j=A_j+B_j$ with the
bounds of \eqref{eq:remainderbounds} using $q'_j$ in the
denominator.

For $p\ge0$ and $q>0$ define
$\psi(p,q)=p\log(p/q)-p+q$ by continuity at zero. Then
\begin{equation}\label{eq:psi}
  0\le\psi(p,q)\le (p-q)^2/q,\qquad
       \psi(p,q)\le |p-q|(1+\log^+(p/q)).
\end{equation}
We will use
\begin{equation}\label{eq:logtail}
  \sum_{x\ge0}p_j(x)\big(1+\log^+(p_j(x)/q'_j(x))\big)^2\ll1.
\end{equation}
By \eqref{eq:actualtail} for the identity projection,
$p_j(x)\ll j^{-r/2}$. Stirling's bound and
$u\log u-u+1\le(u-1)^2$ for $u\ge0$ give
\[
      -\log q'_j(x)\le\tfrac r2\log j+C+C|x-\tau_j|^2/j
                          \qquad(x\in\Z_{\ge0}^r).
\]
Here the Stirling term in each coordinate is at most
$\frac12\log(1+x_i)+O(1)$, and the excess over
$\frac12\log j$ is absorbed in the right side. The
logarithms of $j$ cancel in the upper bound for
$\log^+(p_j/q'_j)$. Equation \eqref{eq:actualmom}
then gives \eqref{eq:logtail}.

Write $p=p_j(x)$ and $q=q'_j(x)$. At points where
$|p-q|\le2|A_j(x)|$, the first bound of \eqref{eq:psi}
and \eqref{eq:remainderbounds} suffice. Elsewhere, if $p<q$
then $\psi(p,q)\le2|B_j(x)|$. If $p\ge q$, use
$p-q\le\sqrt{2|B_j(x)|p}$, Cauchy--Schwarz and
\eqref{eq:logtail}. The sum of $\psi$ on this last set is
$O(\|B_j\|_1^{1/2})$, summable over $j$.
This proves $\sum_{j\in\cJ,\,j\ge j_0}\KL(p_j\wo q'_j)\ll1$.

Finally for every vector $\tau$ of positive means we have
\begin{equation}\label{eq:projectionkl}
    \KL(p_j\wo q_\tau)
       =\KL(p_j\wo q_{\mu_j})+\KL(q_{\mu_j}\wo q_\tau).
\end{equation}
Indeed, the logarithm of $q_{\mu_j}/q_\tau$ is affine on
the support of $q_{\mu_j}$, which contains that of $p_j$,
and the two laws have the same means. Apply
\eqref{eq:projectionkl} with $\tau=\tau_j+\xi$ for large $j$
and with all parameters one for bounded $j$. This proves
\eqref{eq:entropy}. The total variation assertion follows
by Pinsker's inequality.

\subsect{Two useful consequences}
First, the same proof gives a weighted estimate for the
coupling before taking relative entropies. For a measure
$\nu$ write $A_*\nu$ for the image under $A$. Then
\begin{equation}\label{eq:weightl2}
 \sum_{\substack{j\in\cJ\\j\ge j_0}}
      \big(\|A_*R_{j,F}\|_1^2+j^s\|A_*R_{j,F}\|_2^2\big)\ll1.
\end{equation}
Indeed, by Cauchy--Schwarz on the fibers, the first part
of \eqref{eq:remainderbounds} holds after projection
with denominator $A_*q_j^\circ$. This controls its
$\ell^1$ norm squared and $j^s$ times its $\ell^2$ norm
squared, since the maximum of $A_*q_j^\circ$ is
$O(j^{-s})$ by \eqref{eq:pcmax}. The other part is
summable in $\ell^1$. At levels where this other part
dominates, bound one factor in $|A_*R_{j,F}|^2$ by
$O(j^{-s})$ using \eqref{eq:actualtail} and
\eqref{eq:pcmax} directly in \eqref{eq:remainder}.
This proves \eqref{eq:weightl2} without a local estimate
on the small exceptional probability in \eqref{eq:shifterr}.

Second, degree zero is the only term for which the
choice of means affects the summability calculation in this
proof. For the unweighted process the exact cost of replacing
$q_{\mu_j}$ by $q_\tau$ in \eqref{eq:entropy} is given
by \eqref{eq:projectionkl}. For $\tau_i=b_i j$ this is
\[
  \sum_i\left(\mu_{ij}\log\frac{\mu_{ij}}{b_i j}
                  -\mu_{ij}+b_i j\right)
           =\sum_i\frac{(\mu_{ij}-b_i j)^2}{2b_i j}+O(j^{-2})
\]
by \eqref{eq:actualmom}. The displayed leading terms need
not be summable even in dimension one, as in the example
following Theorem~\ref{th:entropy}.

\subsect{Differences of the weighted law}
The same projection estimate gives a bound without a
summation weight even when we retain $F$, provided we
apply one difference. Write
\[
  \nu_j(x)=\E F\ind_{Z_j=x},\quad \bar q_j=q_{(b_i j)_i},
   \qquad
  (\mathcal S_{ij}\nu)(x)=
         \frac{x_i+1}{b_i j}\nu(x+e_i)-\nu(x).
\]
Here $\mathcal S_{ij}\bar q_j=0$ is the Poisson identity
used in Stein's method. For all measures supported on the
nonnegative lattice we keep the extension by zero.

\begin{thm}\label{th:stein}
Let $|F|\le1$ be fixed across the thresholds. For either
choice
\[
   \zeta_j=\Delta_i(\nu_j-(\E F)\bar q_j)
       \quad\text{or}\quad
   \zeta_j=\mathcal S_{ij}\nu_j
\]
and any projection as in \eqref{eq:matrix},
\begin{equation}\label{eq:stein}
     \sum_{j\in\cJ}\big(\|A_*\zeta_j\|_1^2+
                         j^s\|A_*\zeta_j\|_2^2\big)\ll1.
\end{equation}
\end{thm}

\begin{proof}
It suffices to obtain a decomposition of the form
\eqref{eq:remainderbounds} for $\zeta_j$, with the good
part supported on the box of radius $\delta j/2$ about
$\tau_j$ and denominator $q_j^\circ$. Indeed
$\|A_*\zeta_j\|_\infty\ll j^{-s}$ by
\eqref{eq:actualtail} and \eqref{eq:pcmax}. The factor
$(x_i+1)/(b_i j)$ is bounded on this box and the total
contribution off the box is exponentially small by
Cauchy--Schwarz and \eqref{eq:actualmom}--\eqref{eq:actualtail}.
The argument of \eqref{eq:weightl2} then applies.

Work first with $\nu_j^\circ(x)=\E F\ind_{N_j=x}$ and
use the parameters $\tau_{ij}$ in both assertions. For
the first difference use \eqref{eq:centdiff} with $w=e_i$.
For the second, writing $g_j=\nu_j^\circ/q_j^\circ$,
the measure in question is
\[
       q_j^\circ(x)(g_j(x+e_i)-g_j(x)).
\]
From \eqref{eq:gen} the forward difference of $C_\alpha$
is $\sqrt{\alpha_i/\tau_{ij}}\,C_{\alpha-e_i}$ if
$\alpha_i>0$, and zero otherwise. On the degrees
$1\le|\alpha|_1\le j$ the sum of the squared norms in
$\ell^2(1/q_j^\circ)$ is bounded by \eqref{eq:chaos}.
For the higher degrees restrict to the box and use the
bounded ratios of neighboring probabilities as in
Lemma~\ref{lem:diff}. The degree-zero term vanishes.
The tails outside the box have exponentially small
$\ell^1$ norm by the Poisson bound.

Next transfer from $\nu_j^\circ$ to $\nu_j$ using
\eqref{eq:remainder}. For the first differences, the
correction is a sum of second differences of $q_j^\circ$,
of norm $O(1/j)$ in $\ell^2(1/q_j^\circ)$ by
\eqref{eq:raise}. For the second assertion, using parameters
$\tau_{ij}$, the image of $\Delta_l q_j^\circ$ is
$\ind_{i=l}q_j^\circ/\tau_{ij}$ by the degree-one formula.
Both costs are square summable. On the smaller box the
part $A_{j,F}$ in \eqref{eq:remainderbounds} and its
neighbors retain the weighted bound, and the same holds
for $B_{j,F}$ in $\ell^1$. Multiplication by the coordinate
ratio costs a bounded factor there.

Finally change $\tau_{ij}$ to $b_i j$. For the first
assertion integrate the second differences of the Poisson
law along the parameter segment using \eqref{eq:raise}.
The probability ratios to $q_j^\circ$ stay bounded on
the smaller box, so the cost is $O(1/j)$ in the same norm.
For the second assertion the change on the box is bounded
pointwise by $C|\nu_j(x+e_i)|/j$. Its $\ell^1$ norm is
$O(1/j)$ and its projected supremum is $O(j^{-s-1})$.
This last term therefore satisfies \eqref{eq:stein}
directly. The omitted tails and bounded initial indices
cost a bounded amount as above.
\end{proof}

\section{Weighted local estimates}\label{sec:levels}

\subsect{Unweighted levels}
Relative entropy decreases under projection by the
log-sum inequality. Also
$\sum_x(\sqrt{p(x)}-\sqrt{q(x)})^2\le\KL(p\wo q)$,
by the scalar inequality for the logarithm.
Equations \eqref{eq:actualtail} and \eqref{eq:pcmax}
bound the maxima of $A_*p_j,A_*q_{\mu_j}$ by $O(j^{-s})$.
Thus Theorem~\ref{th:entropy} gives, in every fixed dimension,
\begin{equation}\label{eq:unwl2}
        \sum_{j\in\cJ}j^s
               \|A_*p_j-A_*q_{\mu_j}\|_2^2\ll1.
\end{equation}
Use \eqref{eq:pcllt} with parameters $\mu_j$ by
\eqref{eq:actualmom}. The error in $j^s A_*q_{\mu_j}(k)$
relative to $G_j(k)$ in absolute value is $O(j^{-1/2})$.
After squaring and summing with weights $j^{-s}$ this
costs $O(1)$. The indices outside $\cJ$ satisfy
$j>\ell-\log(2\ell)$, so their weights sum to $O(1)$.
Apply the pointwise upper bound there. This proves
\eqref{eq:unweighted}.

\subsect{Retaining a weight}
For the projected variables in the coupling we first have
\begin{equation}\label{eq:transfer}
 \sum_{j\le M} j^s \sup_{k\in\Z^d}
  \left|\E F(\ind_{Y_j=k}-\ind_{Y_j^\circ=k})\right|^2
                      \ll1.
\end{equation}
On $\cJ$, for $j\ge j_0$ apply \eqref{eq:weightl2} and
\eqref{eq:remainder}. The first-difference terms in the
projection of \eqref{eq:remainder} are $O(j^{-s-1/2})$
by \eqref{eq:pclip} applied to translations by the
columns of $A$. For the remaining indices use
\eqref{eq:actualtail} and \eqref{eq:pcmax} as before.
An important feature of \eqref{eq:transfer} is that $F$
can be any random variable of modulus at most one on the
joint space. For any deterministic levels $k_j$ and complex
coefficients $d_j$, it follows that
\begin{equation}\label{eq:visittransfer}
 \E\left|\sum_{j\le T}d_j
          (\ind_{Y_j=k_j}-\ind_{Y_j^\circ=k_j})\right|
                \ll\left(\sum_{j\le T}j^{-s}|d_j|^2\right)^{1/2}.
\end{equation}
Take $F$ to be the conjugate phase of the entire sum
in \eqref{eq:visittransfer}, extended by zero at zero,
and use Cauchy--Schwarz.

We now separate the weight from the model. For
$d=1,2$ set
\[
   B_j=j^s(\ind_{Y_j^\circ=k_j}-p_{0,j}^\circ(k_j)),\qquad
                   w_j=j^{-s}/J_j.
\]
We claim that
\begin{equation}\label{eq:rowvis}
         \sup_j\sum_{l\le M} w_l|\E B_j B_l|\ll1.
\end{equation}
For $j\le l\le2j$, the covariance has absolute value
$\ll(j/(1+l-j))^s$, diagonal included, by conditioning at $j$
and using \eqref{eq:pcmax}. The corresponding sum is
$O(J_{2j}/J_j)=O(1)$, and the same holds for
$j/2\le l\le j$. For $l>2j$ let $\widetilde Y_j^\circ$
be an independent copy of $Y_j^\circ$. By \eqref{eq:pclip}
and \eqref{eq:pctail},
\begin{align*}
 |\E B_j B_l|
  &\le j^s l^s p_{0,j}^\circ(k_j)\,
      \E|p_{j,l}^\circ(k_l-k_j)
             -p_{j,l}^\circ(k_l-\widetilde Y_j^\circ)|\\
  &\ll j^s p_{0,j}^\circ(k_j)
         \frac{|k_j-jm|+\sqrt j}{\sqrt l}
   \ll\sqrt{j/l}.
\end{align*}
Since $w_l\ll1/l$, this and its symmetric counterpart prove
\eqref{eq:rowvis}.

Arguing as in Lemma~\ref{lem:chaos}, we obtain
$\sum_{j\le M} w_j|\E F B_j|^2\ll\E|F|^2$. The $k_j$
can be chosen separately for every $j$ to take the desired
suprema. Use \eqref{eq:transfer} and \eqref{eq:pcllt}
to finish the proof of \eqref{eq:weighted}. Optimality
will follow from Theorem~\ref{th:visits} in
\S\ref{sec:visiting}.

\subsect{Variation of the weighted law}
For a complex measure $\nu$ use $\|\nu\|_1=\sum_x|\nu(x)|$.
There is a useful version for the whole vector,
\begin{equation}\label{eq:weightedtv}
 \sum_{j\le M}\frac1j
  \left\|\E F\ind_{Z_j=\cdot}-(\E F) q_{(b_i j)_i}\right\|_1^2
                      \ll1 .
\end{equation}
To see this in the model, use Cauchy--Schwarz with respect
to $q_j^\circ$. The square of the norm of
$\E (F-\E F)\ind_{N_j=\cdot}$ is bounded by
$\sum_{\alpha\ne0}|a_{j,\alpha}|^2$. Apply
\eqref{eq:chaos}, since $\min(1,|\alpha|_1/j)\ge 1/j$.
The first differences in \eqref{eq:remainder} cost
$O(j^{-1/2})$ in $\ell^1$ by \eqref{eq:raise}, and the
remainder is bounded by \eqref{eq:weightl2} with the identity
projection. The difference between Poisson products with
means $\tau_{ij}$ and $b_i j$ also costs $O(j^{-1/2})$
by integration of \eqref{eq:raise}. At indices outside
$\cJ$ the trivial bound two suffices, as it does for
the bounded initial indices.

\subsect{A short range of consecutive cutoffs}
A separate observation improves the range of averaging
when a target in dimension one follows the mean. It is
particularly useful for the equality in \eqref{eq:intro1}.

\begin{prop}\label{prop:short}
Let $d=1$, and let $\cI=\{H,H+1,\ldots,H+J-1\}$
with $1\le J\le H$ and $H+J-1\le M$. Suppose that
\begin{equation}\label{eq:shortcond}
 \sum_{\substack{p\mid R\\p>z_{H+J-1}}}\frac1p\le C_0,\qquad
       |k_j-k_H-(j-H)m|\le C_0\sqrt J\quad(j\in\cI).
\end{equation}
For $|F|\le1$ fixed across $\cI$ and $b$ a fixed integer,
\begin{align}
 \frac1J\sum_{j\in\cI}
      |\sqrt j\,\Pp(Y_j=k_j)-G_j(k_j)|
    &\ll \frac{\log^{3/2}(2J)}{J^{1/4}},\label{eq:shortone}\\
 \frac1J\sum_{j\in\cI}\sqrt j\,
      |\E F(\ind_{Y_j=k_j}-\ind_{Y_j=k_j+b})|
    &\ll_b\frac{\log^{3/2}(2J)}{J^{1/4}}.\label{eq:shorttwo}
\end{align}
The constants may also depend on $C_0$.
\end{prop}

For fixed polynomials this allows $J$ to tend to infinity
arbitrarily slowly. For example, take $m=0$ and $k_j=0$
as in \eqref{eq:intro1}. One may end the range at
$M=\ell-\log\log(3/2)$ on a translated lattice of times.
The corresponding cutoffs in reverse order are
$(3/2)^{\exp(v)}$, $v=0,\ldots,J-1$, independent of $X$.

\begin{proof}
Use $Y_j^*$ from the original independent-prime model,
so the bounded primes are retained without any Poisson
approximation. For $j<l$ in $\cI$ the law of the independent
increment $Y_l^*-Y_j^*$ has maximum $O((l-j)^{-1/2})$
and changes by $O(|w|/(l-j))$ under a translation by $w$,
in the supremum norm. Indeed, the good primes in
$(z_l,z_j]$ have sums of $\rho_i(p)/p$ equal to
$b_i(l-j)+O(1)$ by \eqref{eq:shortcond}. Apply the argument
of \eqref{eq:characteristic} and integrate with or without
a factor $|w\theta|$. Also
\[
  \sup_k|\sqrt j\,\Pp_*(Y_j^*=k)-G_j(k)|\ll j^{-1/2}
                         \qquad(j\in\cI)
\]
by the proof of \eqref{eq:pcllt}, using \eqref{eq:cum}
and \eqref{eq:shortcond} for the mean and variance errors
$O(1)$. The increments have means $m(l-j)+O(1)$ and
variance $O(1+l-j)$.

We first replace $Y_j$ by $Y_j^*$ in a weighted expression.
Let $h=C_2\log(2J)$ with $C_2$ large enough. The part with
$D>h$ costs $O(J^{-2})$ in the normalized average of
$\sqrt j\,|\E F(\ind_{Y_j=k_j}-\ind_{Y_j^*=k_j})|$
by \eqref{eq:tiltlocal} at zero. Bounded $H$ can be absorbed
in the constants. By \eqref{eq:Eun} at the first scale
$u\ge H^2$, the shift $Y_j-Y_j^*$ is common to the whole
range except on a set of probability
$O(\exp(-c H^2\log(2+H)))$. Choose deterministic phases
for each expectation to attain its absolute value and
include the ratios $\sqrt{j/H}$ in the coefficients $d_j$.
After summing in $j$, the remaining contribution is at most
\[
 \frac{\sqrt H}{J}\E\max_{|w|\le C_3 h}|S_w|,\qquad
 S_w=\sum_{j\in\cI} d_j
          (\ind_{Y_j^*=k_j-w}-\ind_{Y_j^*=k_j}),\quad |d_j|\le\sqrt2.
\]
We have
\[
             \E |S_w|^2
       \ll \frac J{\sqrt H}(1+|w|\log(2J)).
\]
For $j<l$, the difference at $j$ has expected absolute
value $O(H^{-1/2})$ and, conditionally on the past up to $j$,
the difference at $l$ has expectation $O(|w|/(l-j))$.
The diagonal contributes $O(J/\sqrt H)$.

The maximum is nonzero only if
\[
 |Y_H^*-k_H|\le C_3 h+C_0\sqrt J+
            \max_{j\in\cI}|Y_j^*-Y_H^*-m(j-H)|.
\]
The last maximum is independent of $Y_H^*$ and has mean
$O(\sqrt J)$ by Doob's inequality for the centered
increments. The probability of this event is $O(\sqrt{J/H})$
by the atom bound at $H$. Cauchy--Schwarz on the event,
with the square of the maximum bounded by the sum of the
squares, gives $O(J^{-1/4}\log^{3/2}(2J))$ after
multiplication by $\sqrt H/J$. This proves the claimed
replacement. Use the model local estimate for
\eqref{eq:shortone}. For \eqref{eq:shorttwo} replace at
both levels and apply the same bound to the single
difference $S_{-b}$ in the model.
\end{proof}

\section{Returns to a prescribed level}\label{sec:visiting}

The occupation counts also explain the cost of the
additional weight in Theorem~\ref{th:local}. The estimate
\eqref{eq:visittransfer} makes the argument insensitive
to the dependence of the common shift on the whole
factorization.

\subsect{Transfer of moments}
For deterministic lattice levels $k=(k_j)$ put
\[
  \cL_T(k)=\sum_{j\le T}\ind_{Y_j=k_j},\qquad
  \cL_T^\circ(k)=\sum_{j\le T}\ind_{Y_j^\circ=k_j}.
\]
In this and the next section the time indices are positive
integers. For each fixed integer $q\ge1$ we have
\begin{equation}\label{eq:visitmoment}
    \sup_k\big(\|\cL_T^\circ(k)\|_q+\|\cL_T(k)\|_q\big)
                                                \ll_q J_T .
\end{equation}
For the first term expand the power and order the distinct
times $j_1<\cdots<j_b$, $b\le q$. By independent increments
and \eqref{eq:pcmax} the joint probability is at most
$C^b\prod_{i=1}^b(j_i-j_{i-1})^{-s}$, with $j_0=0$ here.
The sum over such times is $O_q(J_T^b)$.

For the second term remove indices $z_j<L^2$ first.
Their contribution in $L^q$ is $O_q(1)$ by
\eqref{eq:actualtail} and
$\sum_{j>\ell-\log(2\ell)}^{M}j^{-s/q}\ll_q1$.
For the remaining indices, the sum of the $q$th roots of
the failure probabilities in \eqref{eq:shifterr} is
bounded. On the agreement event at each time we have
$Y_j=Y_j^\circ+A U$. H\"older's inequality and the triangle
inequality give
\[
 \|\cL_T(k)\|_q
 \ll_q 1+\sum_{w\in\Z^r}\Pp(U=w)^{1/(2q)}
                         \|\cL_T^\circ(k-Aw)\|_{2q},
\]
where $k-Aw$ denotes the translation of the entire sequence.
Use \eqref{eq:shiftlaw} to conclude.

Since $J_T\to\infty$ in both dimensions,
\eqref{eq:visittransfer} transfers any limit law for
$\cL_T^\circ(k)/J_T$ to $\cL_T(k)/J_T$, with convergence
of all moments by \eqref{eq:visitmoment}. The same applies
jointly to any fixed number of level sequences and to
their occupation counts with bounded deterministic weights
on the time indices.

\subsect{The central level}
Let $k_j=jm+O(1)$. Terms with repeated times in the
moment of order $q$ contribute $O_q(J_T^{q-1})$ in the
model. For distinct times use \eqref{eq:pcllt}.
Writing $u_i$ for the successive gaps starting from time
zero, we obtain
\begin{equation}\label{eq:sumgaps}
 \E\cL_T^\circ(k)^q
       =q!\,c_V^q\sum_{\substack{u_i\ge1\\u_1+\cdots+u_q\le T}}
                  (u_1\cdots u_q)^{-s}+o(J_T^q).
\end{equation}
Indeed, for each transition the error after replacing
the main factor by $c_V u_i^{-s}$ is $O(u_i^{-s-1/2})$,
whose sum is $o(J_T)$. The constants may depend on the
bound for the perturbations of $jm$.

For $d=1$ the sum over gaps in \eqref{eq:sumgaps} is
asymptotic to
\[
 T^{q/2}\int_{\substack{v_i>0\\\sum v_i\le1}}
                 \prod_i v_i^{-1/2}\dd v_1\cdots\dd v_q
       =T^{q/2}\frac{\pi^{q/2}}{\Gamma(1+q/2)} .
\]
The Riemann sum near a face $v_i\le\ep$ costs
$O_q(\sqrt\ep)$ after normalization. The limiting
moments after division of the count by $\sqrt T$ are
$q!/( (2V)^{q/2}\Gamma(1+q/2))$, those of
$|G|/\sqrt V$. For $d=2$ compare the sum with the
two cubes $u_i\le T/q$ and $u_i\le T$. This gives the
equivalent $(\log T)^q$ and the exponential moments
$q!$ after division of the count by $c_V\log T$.
Both laws are determined by their moments. This proves
the central cases of Theorem~\ref{th:visits}.

\subsect{Optimality in Theorem~\ref{th:local}}
For $k_j=jm$ the limiting variable $Z$ of
$\cL_T/J_T$ has expectation $c_V$ and is nonconstant.
For each $T$ choose the weight
\[
                  F=\ind_{\cL_T>c_V J_T}.
\]
This is one and the same function of the integers at every
time $j\le T$. Writing
$E_j=j^s\E F\ind_{Y_j=jm}-c_V\E F$, we have
\begin{equation}\label{eq:positive}
 \frac1{J_T}\sum_{j\le T}j^{-s} E_j
       =\E(\cL_T/J_T-c_V)_+
                      \longrightarrow \E(Z-c_V)_+>0.
\end{equation}
If \eqref{eq:weighted} held uniformly after multiplying
its weights by $v_j>0$ with $v_j\to\infty$, then
Cauchy--Schwarz would bound the sum on the left before
division by $J_T$ by
\[
        O\left(\left(\sum_{j\le T} j^{-s} J_j/v_j\right)^{1/2}\right)
                                       =o(J_T).
\]
This contradicts \eqref{eq:positive}. In dimension two
the limit in \eqref{eq:positive} is $c_V/e$.

\section{Joint limits for moving targets in the plane}\label{sec:curves}

Suppose $d=2$. A displacement of order $\sqrt j$ changes
the leading probability of a visit, whereas a smaller
displacement can change the probability of a second
visit soon after the first. The next result separates
these two effects.

Take a finite collection of target sequences indexed by
$a$ and a finite set $\cA\subset(0,1/2)$. Suppose that
\begin{equation}\label{eq:curves}
 k_a(j)=jm+\sqrt j\,x_a+
           \sum_{\beta\in\cA} j^\beta v_{a,\beta}+O(1)
                                 \quad\text{in }\Z^2
\end{equation}
for fixed real vectors $x_a,v_{a,\beta}$. Any rounding
rule with bounded error is allowed. Group the targets
according to their common value $x=x_a$. Within a group set
\begin{align*}
 \rho_x&=\exp(-x^\tran V^{-1}x/2),\\
 \beta_{ab}&=\max\big(\{0\}\cup
        \{\beta\in\cA:v_{a,\beta}\ne v_{b,\beta}\}\big),
        \qquad K_{ab}=1-2\beta_{ab}.
\end{align*}
Write $K_x$ for the matrix of the group, with diagonal
entries one. For each target consider the random measure
on $[0,1]$
\begin{equation}\label{eq:measure}
  \cM_{a,T}=\frac1{c_V\log T}\sum_{j\le T}
             \ind_{Y_j=k_a(j)}\,\delta_{\log j/\log T}.
\end{equation}

\begin{thm}\label{th:curves}
The random measures $\cM_{a,T}$ converge jointly in law
for weak convergence of finite measures. Groups belonging
to distinct $x$ have independent limits. For nonnegative
continuous or step functions $h_a$ on $[0,1]$ put
$H_x(u)=\diag(h_a(u):x_a=x)$. Then
\begin{align}
 &\lim_{T\to\infty}\E\exp\left(-\sum_a\int h_a\dd\cM_{a,T}\right)
                 \notag\\
 &\quad=\exp\left(-\sum_x\rho_x\int_0^1
       \vect^\tran H_x(u)(I+u K_x H_x(u))^{-1}\vect\dd u\right),
                                                        \label{eq:laplace}
\end{align}
where $\vect$ is the column vector of ones of the
appropriate size. The integrals against any fixed finite
list of such functions converge also in joint moments.
\end{thm}

For a single target with displacement $x$, the Laplace
transform of the limiting mass of $(s_1,s_2]$ at
$\lambda\ge0$ is
\begin{equation}\label{eq:incrementlaw}
        \left(\frac{1+s_1\lambda}{1+s_2\lambda}\right)^{\rho_x}.
\end{equation}
In particular the total mass has the gamma law of shape
$\rho_x$ and scale one. Masses of disjoint time intervals
are independent in the limit, jointly over all targets.
For two targets in a group, the covariance of their total
masses tends to $\rho_x K_{ab}$ by the quadratic term in
the logarithm of \eqref{eq:laplace}. Thus the limiting
correlation is $1-2\beta_{ab}$. Bounded changes of the
targets give the same limiting masses even for levels of
opposite parity.

The exponential law and the logarithmic change of time
have classical precedents in planar occupation theory
\cite{DarlingKac,ErdosTaylor,KK}. In particular, N\'andori
and Shen \cite[Theorem~1 and Definition~1]{NS} prove
convergence in the $M_1$ topology for the local time at the
origin of a planar simple random walk on logarithmic time.
After normalization to unit limiting mean at time one,
their increments have the transform above with $\rho_x=1$.
Here the finite measures describe simultaneous visits of
the arithmetic counts to several moving targets. Their
joint law also records the separation exponents $\beta_{ab}$.

\subsect{Records among the gaps}
By \eqref{eq:visittransfer} and \eqref{eq:visitmoment}
we can use $Y_j^\circ$ in place of $Y_j$. For bounded
$h_a$ as in the theorem, expand the moment of order $q$
of
\[
  \frac1{c_V\log T}\sum_{j\le T}\sum_a
       h_a(\log j/\log T)\ind_{Y_j^\circ=k_a(j)}.
\]
Repeated times cost $O_q(1/\log T)$ by the estimate
leading to \eqref{eq:visitmoment}, with constants also
depending on the functions and targets. Indeed the
product of the indicators at a single time vanishes
unless the requested levels coincide there. For distinct
times $j_1<\cdots<j_q$, there is a factor $q!$ and a
choice of a word $a_1,\ldots,a_q$ specifying the targets
in time order. Write $g_i=j_i-j_{i-1}$, with $j_0=0$ in
this calculation. The required displacement at the first
time is $k_{a_1}(j_1)$, and at later times it is
$k_{a_i}(j_i)-k_{a_{i-1}}(j_{i-1})$.

Factor $c_V/g_i$ out of each transition probability.
The remaining ratios are bounded by \eqref{eq:pcmax}.
Thus the sums over gaps can be evaluated as expectations
for independent $g_i$ on $[1,T]\cap\Z$ with probabilities
proportional to $1/g_i$. Replacing the harmonic sum
by $\log T$ costs $o(1)$ in the normalized moment. The
condition $\sum_i g_i\le T$ discards probability $o(1)$,
since failure requires some $g_i>T/q$. We set the
integrand equal to zero there.

The random vector of $(\log g_i)/\log T$ converges in law
to independent variables $U_i$ uniform on $[0,1]$.
By using common uniform quantiles we can take this
convergence almost surely. With probability one the $U_i$
are positive and distinct. Call $i$ a record if $U_i$
exceeds all its predecessors and include $1$ as a record.
At index $i$, the limit of $\log j_i/\log T$ is the height
$u$ of the latest record, including index $i$.

At a record, $j_{i-1}/g_i\to0$. After subtracting $mg_i$,
the required displacement divided by $\sqrt{g_i}$ tends
to $x_{a_i}$. Thus the transition ratio tends to
$\rho_{x_{a_i}}$ by \eqref{eq:pcllt}.

At a nonrecord, $g_i/j_{i-1}\to0$. The variation along
a single curve between the two times, with the linear
part removed, is $O(g_i/\sqrt{j_{i-1}}+1)=o(\sqrt{g_i})$.
A switch between different groups adds a vector of norm
comparable to $\sqrt{j_{i-1}}$, so the ratio tends to zero
by \eqref{eq:pcllt}. Within a group a switch between
$a=a_{i-1}$ and $b=a_i$ has size comparable to
$j_{i-1}^{\beta_{ab}}$ if $\beta_{ab}>0$, and bounded
size otherwise. The limiting ratio is one for
$U_i>2\beta_{ab}u$ and zero for $U_i<2\beta_{ab}u$.
Equality has probability zero. The same holds for any
prescribed discontinuity of a step function at a record
height. These calculations are justified by dominated
convergence using \eqref{eq:pcmax}.

\subsect{Summing the records}
Each record of height $u$ starts a block ending just
before the next record. In a block of length $b$ the
next $b-1$ variables are integrated in $[0,u]$. Each
transition from $a$ to $a'$ in the same group contributes
the length $u K_{aa'}$. All the functions $h_a$ within
the block are evaluated at $u$. After summing over the
letters of this block, its contribution, apart from the
record differential $\dd u$, is
\[
  B_b(u)=\sum_x\rho_x u^{b-1}\vect^\tran H_x(u)
                           (K_x H_x(u))^{b-1}\vect .
\]
In particular a change of group is possible only at the
start of a new block.

Let $m_q$ be the limiting moment and $m_0=1$.
Summing the possible block lengths with the record heights
in increasing order gives, first as formal series,
\begin{align}
  \sum_{q\ge0}\frac{z^q m_q}{q!}
   &=1+\sum_{p\ge1}\int_{0<u_1<\cdots<u_p<1}
        \prod_{i=1}^{p}
             \left(\sum_{b\ge1}z^b B_b(u_i)\right)
                                \dd u_1\cdots\dd u_p\notag\\
   &=\exp\left(\int_0^1\sum_{b\ge1}z^b B_b(u)\dd u\right).
                                                        \label{eq:records}
\end{align}
The second equality uses symmetry of the product after
summing all block lengths. This accounts for the factor
$1/p!$. The series converges near zero, since
$\sup_u |B_b(u)|$ grows at most exponentially in $b$.
Consequently the moments determine a unique distribution,
and the first moment already gives tightness. Summing the
matrix series at $z=-\lambda$ gives \eqref{eq:laplace}
with functions $\lambda h_a$ for sufficiently small
$\lambda>0$.

Each matrix $K_x$ is positive semidefinite. Indeed, for
$0<t<1$ the pairs that agree in all coefficients at
exponents $\beta\ge t/2$ form an equivalence relation.
Integrating the corresponding matrices of zeros and ones
in $t$ gives $K_x$. For the diagonal matrix $H=H_x(u)$,
\[
 H(I+\lambda u K_x H)^{-1}
   =H^{1/2}(I+\lambda u H^{1/2}K_x H^{1/2})^{-1}H^{1/2}.
\]
It follows that the right side of the Laplace formula
is holomorphic in $\Re\lambda>0$, as is the transform of
the limiting distribution. Analytic continuation gives
the result at $\lambda=1$.

The expectations of the total masses are bounded, so
the random measures on $[0,1]$ are tight. Their limiting
Laplace functionals on continuous functions determine the
joint law. The expected limiting measure for each target
is $\rho_{x_a}\dd u$, by the linear term in
\eqref{eq:records}. Thus each deterministic singleton has
zero limiting mass almost surely. The step function
limits are consequently the integrals of these functions
against the same limiting measures. Joint moments follow
by polarization and \eqref{eq:visitmoment}. The exponent
in \eqref{eq:laplace} is additive across groups and over
disjoint intervals, giving the asserted independence.
This proves Theorem~\ref{th:curves} and completes
Theorem~\ref{th:visits}.

\section{The sign carried by the small factors}\label{sec:signs}

For this section let $n$ be uniform in $(X,2X]$ with $P$
fixed, nonconstant and squarefree over $\Q$. Write $b$
for its number of irreducible factors. No small-prime
conditions are imposed. Take
\[
  Z_j=\Omega_{>z_j}(|P(n)|),\qquad
  S_j=(-1)^{\Omega_{\le z_j}(|P(n)|)},\qquad
  W=1\quad\text{or}\quad W=\mu^2(|P(n)|),
\]
where $\mu$ denotes the M\"obius function. The full sign
$f=W\lambda(|P(n)|)$ is respectively the Liouville or
M\"obius function of $|P(n)|$. Put
\[
  B_X=\E f,\quad m_X=\E W,\quad
  \pi_j=\Pois(bj),\quad g_j(k)=
       \frac{\exp(-(k-bj)^2/(2bj))}{\sqrt{2\pi b}} .
\]
We give the dependence of the small sign on the exact
large-factor count in terms of just $B_X$ and $m_X$.

\begin{thm}\label{th:small}
For $\varepsilon\in\{1,-1\}$ write
$p_{j,\varepsilon}(k)=\E W\ind_{S_j=\varepsilon,\,Z_j=k}$ and
$u_{\varepsilon,k}=(m_X+\varepsilon(-1)^k B_X)/2$.
Define
\begin{align*}
 D_j &= \sum_{\varepsilon=\pm1}\sum_{k\ge0}
       |p_{j,\varepsilon}(k)-u_{\varepsilon,k}\pi_j(k)|,\\
 E_j &= \sup_{k\ge0,\,\varepsilon=\pm1}
       |\sqrt j\,p_{j,\varepsilon}(k)-u_{\varepsilon,k}g_j(k)|.
\end{align*}
Then
\begin{equation}\label{eq:bothsigns}
            \sum_{j\le\ell}\frac{D_j^2+E_j^2}{j}\ll_P1 .
\end{equation}
In particular the entire profile of frequencies satisfies
\begin{equation}\label{eq:frequency}
 \sup_{\theta\in\R}
  \left|\E W S_j e^{\ii\theta Z_j}
            -B_X\exp\{-bj(1+e^{\ii\theta})\}\right|\le D_j .
\end{equation}
\end{thm}

\begin{proof}
Use $f=W S_j(-1)^{Z_j}$ to obtain the exact identity
\[
  2p_{j,\varepsilon}(k)
      =\E W\ind_{Z_j=k}+\varepsilon(-1)^k\E f\ind_{Z_j=k}.
\]
The two weights $W,f$ are independent of the choice of $j$.
Equations \eqref{eq:weighted} and \eqref{eq:weightedtv}
give \eqref{eq:bothsigns}. For $|u(k)|\le1$,
\begin{equation}\label{eq:profile}
 \left|\E W S_j u(Z_j)
          -B_X\sum_{k\ge0}(-1)^k\pi_j(k)u(k)\right|\le D_j .
\end{equation}
Take $u(k)=e^{\ii\theta k}$ for \eqref{eq:frequency}.
\end{proof}

For $W=1$ the best probability of guessing $S_j$ given
$Z_j$ is $(1+|B_X|)/2+O(D_j)$ by \eqref{eq:profile}.
The function $u(k)=(-1)^k$ already attains correlation
$|B_X|$ in absolute value. Away from the frequency $\pi$
modulo $2\pi$ by at least $T/\sqrt j$, the modulus of the
expectation in \eqref{eq:frequency} is at most
$D_j+\exp(-c b T^2)$. In the remaining range, for bounded $t$,
\[
   \E W S_j e^{\ii\pi Z_j+\ii t(Z_j-bj)/\sqrt j}
          =B_X e^{-bt^2/2}+O_t(D_j+j^{-1/2}) .
\]
Thus removing all the other frequencies would still leave
the unknown amplitude $B_X$.

\subsect{A summable error away from parity}
Set $u_j(k)=\E W S_j\ind_{Z_j=k}$. Theorem~\ref{th:stein}
applied to the full sign gives
\begin{align}
  &\sum_{j\le\ell}\left(\sum_{k\ge0}
       \left|u_j(k)+\frac{k+1}{bj}u_j(k+1)\right|\right)^2\ll_P1,
                                                         \label{eq:steinsign}\\
  &\sum_{j\le\ell}\sup_{\theta\in\R}|1+e^{\ii\theta}|^2
       \left|\E W S_j e^{\ii\theta Z_j}
         -B_X\exp\{-bj(1+e^{\ii\theta})\}\right|^2\ll_P1 .
                                                      \label{eq:strongfreq}
\end{align}
Indeed $\nu_j(k)=(-1)^k u_j(k)$ in that theorem. The
second choice of $\zeta_j$ gives \eqref{eq:steinsign}
and Fourier transformation of the first gives
\eqref{eq:strongfreq}. In particular, if $0<\eta\le\pi$,
\begin{equation}\label{eq:band}
   \sum_{j\le\ell}
     \sup_{\dist(\theta,\pi+2\pi\Z)\ge\eta}
        |\E W S_j e^{\ii\theta Z_j}|^2\ll_P\eta^{-2}.
\end{equation}
For the model term use
$\sum_{j\ge1}\exp(-c b j\eta^2)\ll\eta^{-2}$.
Thus away from any fixed neighborhood of parity the
number of indices at which a correlation exceeds $\ep$
in absolute value is bounded by $O_P((\ep\eta)^{-2})$.
At parity itself the multiplier in \eqref{eq:strongfreq}
vanishes.

\subsect{Proof of Corollary~\ref{cor:one}}
Let $k_j=2\lfloor bj/2\rfloor+(j\bmod2)$, so
$|k_j-bj|\le1$ and $(-1)^{k_j}=(-1)^j$. For $b=1$ we have
$k_j=j$. Put
\[
             R_j=2\sqrt{2\pi b j}\,\E W\ind_{S_j=1,\,Z_j=k_j}.
\]
By \eqref{eq:bothsigns},
\begin{equation}\label{eq:alternating}
        \sum_{j\le\ell}\frac{|R_j-m_X-(-1)^j B_X|^2}j\ll_P1.
\end{equation}
If $B_X\ge\delta>0$, then all even $j\le\ell$ apart from
a set of reciprocal sum $O_P(\delta^{-2})$ have
$R_j\ge m_X+\delta/2$. For $B_X\le-\delta$ the same conclusion
holds for the odd indices.

For $P(n)=n^2+1$ and $W=1$, \eqref{eq:open} implies
$\limsup_X(R_j-1)\le\delta/4$ at all sufficiently large
indices in the assumed set. Choose a finite collection of
indices of the relevant parity, all sufficiently large,
whose reciprocal sum exceeds the exceptional bound. For $X$
large enough all these indices lie below $\ell$ and satisfy
$R_j\le1+\delta/3$. This rules out a sequence of biases of
either fixed sign with modulus at least $\delta$. Since
$\delta$ is arbitrary, $B_X=o(1)$, and dyadic summation
proves the corollary. The same proof applies to any $P,W$
in this section under the condition
$\limsup_j\limsup_X(R_j-m_X)\le0$ on such a set.

\subsect{An averaged equivalence}
For $1\le J\le\ell$, write $H_J=\sum_{j\le J}1/j$.
Equation \eqref{eq:alternating}, Cauchy--Schwarz and
$\sum_{j\le J}(-1)^j/j=O(1)$ give
\begin{align}
  \frac{2}{H_J}\sum_{j\le J}\frac{(R_j-m_X)_+}j
       &=|B_X|+O_P(H_J^{-1/2}),\label{eq:equiv}\\
  \frac1{H_J}\sum_{j\le J}\frac{R_j^2}j
       &=m_X^2+B_X^2+O_P(H_J^{-1/2}).\label{eq:equivsq}
\end{align}
For the first line we used the fact that the positive part
is $1$-Lipschitz. Thus vanishing of the left side in
\eqref{eq:equiv} for any $J=J(X)\to\infty$ with $J\le\ell$
is equivalent to $B_X=o(1)$. For the M\"obius function no
asymptotic for squarefree values is needed for either identity.

There is also a test using two independent integers. Denote
the second copy by primes and put
\[
  C_j=\sqrt j\,\E W W'\ind_{S_j=S'_j,\,Z_j=Z'_j}.
\]
On the event $Z_j=Z'_j$ we have
$2WW'\ind_{S_j=S'_j}=WW'+ff'$. Apply
\eqref{eq:weighted} with projection $(1,-1)$ separately to
the weights $WW'$ and $ff'$. The result is
\begin{equation}\label{eq:collision}
   \sum_{j\le\ell}\frac1j
         \left|C_j-\frac{m_X^2+B_X^2}{4\sqrt{\pi b}}\right|^2
               \ll_P1 .
\end{equation}
One can instead take the second polynomial at a shifted
argument if the two translates are coprime over $\Q$.
The same proof replaces $m_X^2+B_X^2$ by $\E WW'+\E ff'$.

\subsect{Removing small divisors of the large-prime part}
The signed expectation needed at the central level can
also be written as a sum over divisors. We specify which
terms already admit cancellation. In this paragraph
$W=1$, or $W=\mu^2(|P(n)|)$ with $P(n)=n^2+1$.
For general $P$ one can also take $W$ to be the indicator
of no square of a prime up to $z_j$ dividing $P(n)$ in
\eqref{eq:removed} below.

Fix $0<\eta<1$, $A_0\ge1$. Let the coefficients $a_d$ be
supported on $d$ with all prime factors above $z_j$ and
satisfy $|a_d|\le A_0^{\Omega(d)}$. For each sufficiently
large fixed $j$,
\begin{equation}\label{eq:removed}
 \limsup_{X\to\infty}
    \left|\E W S_j
       \sum_{\substack{d\mid |P(n)|\\d\le X^{1-\eta}}}a_d\right|
                 \ll_{P,\eta,A_0}\exp(-c_\eta j e^j).
\end{equation}
To see this, first use $W=1$ or the small-prime square
condition. In each root class modulo $d$ write $n=a+dt$.
The resulting interval contains at least $X^\eta/2$
integers. At primes up to $z_j$ this affine change permutes
all residue classes modulo every prime power. The proof
of Lemma~\ref{lem:relative} therefore applies to this
small-prime list with $\sigma=\eta/2$ and $u=e^j$, once
$X$ is sufficiently large in terms of $j$. The total
variation distance to the product model is
$O(\exp(-c_\eta j e^j))$ by summing the relative errors
and adding the two tails. The model expectation of $W S_j$
tends to zero for fixed $j$. At good primes the local
factors are $1-2\rho(p)/p+O_P(p^{-2})$ in both cases,
where $\rho(d)$ counts the roots of $P$ modulo $d$.

Each residue class has probability at most $2/d$.
The bound for summing the errors is
\[
 \sum_{\substack{d\le X^{1-\eta}\\p\mid d\Rightarrow p>z_j}}
         \frac{A_0^{\Omega(d)}\rho(d)}{d}
       \le\prod_{z_j<p\le X}
          \left(1+\sum_{a\ge1}\frac{A_0^a\rho(p^a)}{p^a}\right)
                 \ll\exp(O_{P,A_0}(j+1)).
\]
Here $z_j\to\infty$ for fixed $j$. The root bound of
\S\ref{sec:arithmetic} and Mertens' theorem apply.
For $n^2+1$ the probability of a prime square with
$p>z_j$ is
$O(\sum_{p>z_j}p^{-2}+\pi(3X)/X)=o(1)$ by counting at
most two classes modulo $p^2$. The sum of the coefficient
moduli over eligible divisors of a value is bounded in
terms of $j,A_0,P$ alone since $Z_j\le B e^j$. This
allows the full squarefree indicator in this case
and proves \eqref{eq:removed}.

For each eligible $d$ put
\[
       a_{d,k}=[T^k]\,T^{\Omega(d)-\omega(d)}(T-1)^{\omega(d)}
\]
and set $a_{d,k}=0$ otherwise. Telescoping the local factors
gives
\[
       \ind_{Z_j=k}=\sum_{d\mid|P(n)|}a_{d,k},
                 \qquad |a_{d,k}|\le 2^{\Omega(d)}.
\]
Thus \eqref{eq:removed} removes all terms up to
$X^{1-\eta}$ at a cost tending to zero even after
multiplication by $\sqrt j$ and then passage to the limit
in $j$. For instance, for $n^2+1$ it would suffice to prove
\begin{equation}\label{eq:unknown}
 \lim_{j\to\infty}\limsup_{X\to\infty}\sqrt j
  \left|\E W S_j
       \sum_{\substack{d\mid n^2+1\\d>X^{1-\eta}}}a_{d,j}\right|=0 .
\end{equation}
Indeed, on $Z_j=j$ the small sign times $W$ is $(-1)^j f$.
Use \eqref{eq:weighted} for $F=f$ and the same finite-set
argument as for Corollary~\ref{cor:one}. The complementary
divisor in \eqref{eq:unknown} is $O(X^{1+\eta})$. The
cancellation among the large-divisor terms is open.

\subsect{The final threshold}
In the example following Lemma~\ref{lem:poisson}, the
process $N_j+U$ satisfies the conclusion of the entropy
argument in \S\S\ref{sec:charlier}--\ref{sec:entropy}.
Indeed the coupling is exact with bounded $U$, and the
moment, tail and atom bounds follow from the corresponding
Poisson estimates. Yet the last variable is always even.
Projecting to parity shows that the relative entropy at the
last threshold alone is at least $\log 2-o(1)$. The example
concerns the strength of the estimates. It makes no claim
about the realizability of such a shift by a polynomial.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches and
internal checks. These are proposed proofs. No part is
claimed to have been verified and understood by a human.
The accompanying file \texttt{visits\_checks.js} tests finite
examples of the coupling, the sign identities, the Charlier
calculations and the moment recursions. The asymptotic
statements rely on the proofs above.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}